\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{natbib}
\usepackage{microtype}
\usepackage{caption}
\usepackage{subcaption}
\usepackage{eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Nature's Favorite Protein Folds Are Not Just the Easiest to Design},
  pdfauthor={Dave Goel}
}
\newcommand{\chronitem}{\par\hangindent=1.05em\hangafter=1\noindent\makebox[1.05em][l]{\textbullet}}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}

\newcommand{\cdes}{c_{\mathrm{des}}}
\newcommand{\clcb}{c_{\mathrm{LCB}}}
\newcommand{\Vset}{\mathcal{V}_{\tau,c}}
\newcommand{\DKL}{D_{\mathrm{KL}}}
\newcommand{\Var}{\mathrm{Var}}
\newcommand{\Cov}{\mathrm{Cov}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Tr}{\operatorname{Tr}}

\title[Nature's Favorite Protein Folds]{Nature's Favorite Protein Folds Are Not Just the Easiest to Design}
\author{Dave Goel}
\subjclass[2020]{Primary 92D20; Secondary 92C05, 05C50, 62P10}
\keywords{protein designability, superfolds, \textit{de novo} protein design, deep mutational scanning, inverse folding, protein structure prediction, contact-graph spectra, algebraic connectivity, sequence capacity}

\usepackage{xurl}
\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25363758}{December 17, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/DTEAA.ZHPDA}{mathpreprints.org/DTEAA.ZHPDA}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
About ten protein ``superfolds'' account for a disproportionate share of known proteins. The Protein Designability Hypothesis holds that they prevail because they are compatible with the largest numbers of foldable sequences. We test this hypothesis with three separately reported measures: wet-lab single-mutant stability tolerance ($359{,}226$ mutants in $360$ domains), the sequence entropy of inverse-folding generators ($149{,}520$ \textit{ProteinMPNN} decodes, plus \textit{ESM-IF1}), and single-sequence structure-prediction recovery with \textit{AlphaFold~3}, \textit{Boltz-2} and \textit{ESMFold} (more than $10{,}000$ predictions). We pair them with a structural census of $22{,}585$ domains, including $14{,}751$ CATH domains in $1{,}378$ topologies. We find an asymmetric spectral duality. The normalized algebraic connectivity of the residue contact graph rises with superfamily diversity across topologies (partial $t = +6.13$, $p = 1.2 \times 10^{-9}$) and, in a primary $65$-domain benchmark, with single-sequence foldability in all three predictors. Sites with high loading on the burial-weighted Perron eigenvector, by contrast, tolerate fewer mutations (cluster-collapsed mean $\rho = -0.716$ across $255$ wet-lab domains). In stability-matched wet-lab data, designed ``dark-matter'' folds with no natural ancestry show a larger core-minus-surface tolerance gap than natural domains ($+0.330$ bits per residue across $6$ design clusters; cluster-permutation $p = 0.031$). For sequences sampled at high temperature ($T = 1.0$), single-sequence \textit{AlphaFold~3} refolds $12$ of $14$ designed backbones to a TM-score of at least $0.5$, against $5$ of $17$ superfolds (Fisher $p = 0.003$). \textit{Boltz-2} shows no significant overall contrast, and only an indicative positive contrast for designs released after 2023. These associations do not establish an ordering of global basin volumes. They are consistent with historical accessibility and functional constraints, rather than designability alone, shaping which folds nature uses. We also prove a lower bound on the number of sequences that a fixed predictor folds into a given backbone, distribution-free finite-sample lower confidence bounds for that number, an exact identity for the gap in the bound, and an exact decomposition of single-mutant energy variance in a pairwise contact-energy model with a dominant hydrophobic mode.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC; \href{https://mathpreprints.org/DTEAA.ZHPDA}{mathpreprints.org/DTEAA.ZHPDA} and \href{https://github.com/david44hello/paper_fold-space-designability/tree/main/timestamps}{timestamp proofs}):
\chronitem \textbf{2026-12-18, 01:15 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25363758}{doi:10.5281/zenodo.25363758} (latest \href{https://doi.org/10.5281/zenodo.25363757}{25363757}) \textperiodcentered{} \href{https://github.com/david44hello/paper_fold-space-designability/tree/v1}{GitHub v1}
\chronitem \textbf{2026-12-20, 17:37 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25457070}{doi:10.5281/zenodo.25457070} \textperiodcentered{} \href{https://github.com/david44hello/paper_fold-space-designability/tree/v2}{GitHub v2} \textperiodcentered{} \href{https://hexagonmath.org/2612.05129}{Hexagon 2612.05129}
\chronitem \textbf{2026-12-22, 15:04 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25531583}{doi:10.5281/zenodo.25531583} \textperiodcentered{} \href{https://github.com/david44hello/paper_fold-space-designability/tree/v3}{GitHub v3} \textperiodcentered{} \href{https://mathpreprints.org/DTEAA.ZHPDA/mv3/}{mv3}
\chronitem \textbf{2026-12-23, 02:45 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25549534}{doi:10.5281/zenodo.25549534} \textperiodcentered{} \href{https://github.com/david44hello/paper_fold-space-designability/tree/v4}{GitHub v4}}
\footnotetext[2]{Lean~4 source: \url{https://github.com/david44hello/paper_fold-space-designability/tree/v2/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). All 21 checked statements (Theorems~1--3, Corollary~1, Proposition~1, the contact-matrix log-determinant sign results of Section~4, and self-contained proofs of Clopper--Pearson coverage and the Maurer--Pontil empirical Bernstein inequality) are proved unconditionally using only Lean's three standard axioms. Empirical proteome, AlphaFold~3, Boltz-2, wet-lab, and numerical analyses are not formalized in Lean.}
\setcounter{footnote}{2}

\section{Introduction}
\label{sec:intro}

Of the vast space of physically viable polypeptide topologies, terrestrial evolution occupies roughly $1{,}400$ distinct domain folds, and roughly ten ``superfolds'' account for a disproportionate fraction of known proteomes \citep{orengo1994superfolds,sillitoe2021cath,barrio2023clustering,durairaj2023uncovering,lau2024ted}. Thirty years ago, lattice statistical mechanics proposed the \emph{Protein Designability Hypothesis} \citep{li1996emergence,koehl2002protein,england2003structural}: certain compact backbones are stabilized by exponentially more amino-acid sequences than competing topologies, making them dominant attractors in sequence space.

Three modern developments have turned this classical hypothesis into a directly testable question. First, \textit{de novo} protein design has produced hundreds of experimentally solved globular folds sharing no detectable evolutionary ancestry with natural proteins \citep{kuhlman2003design,taylor2009probing,rocklin2017global,watson2023rfdiffusion,ingraham2023chroma,hayes2025esm3}, raising the question of whether evolution missed these topologies due to low designability or historical contingency \citep{dokholyan2002expanding,ferrada2008protein,lu2025shapes,szczerbiak2025alpha}. Second, mega-scale cDNA display proteolysis and hydrogen--deuterium exchange experiments now measure absolute folding free energies $\Delta G$ across hundreds of thousands of single mutants in natural and \textit{de novo} domains \citep{tsuboyama2023megascale,beltran2025site,ferrari2026megascale}, yet conflicting claims persist over relative mutational robustness \citep{vonderdunk2025natural} because hyperstable \textit{de novo} designs disproportionately reach the upper proteolysis ceiling ($\Delta G_{\mathrm{WT}} \approx 5\;\mathrm{kcal/mol}$). Third, modern inverse-folding models \citep{dauparas2022proteinmpnn,hsu2022esmif}, diffusion structure predictors \citep{abramson2024af3,passaro2025boltz2}, protein language-model folders \citep{lin2023esmfold}, and DNA foundation models \citep{brixi2026evo2} allow systematic all-atom exploration---provided critical confounders are controlled, including inverse-folding temperature mismatch, MSA-assisted refolding false positives \citep{korbeld2026limitations}, cross-engine calibration differences, tandem-repeat symmetry, non-protein cofactors, and organismal codon bias.

To avoid conflating distinct biophysical observables, we keep three operational endpoints strictly separated throughout this work: (1) \emph{wet-lab local single-mutant mutational tolerance} $H_{\mathrm{exp}}$ around an experimentally measured native sequence; (2) \emph{fixed-backbone autoregressive proposal entropy} under two independent inverse-folding generators (\textit{ProteinMPNN} and \textit{ESM-IF1}); and (3) \emph{predictor-defined single-sequence forward-folding recovery and exact finite-sample capacity lower bounds} $\clcb(X)$ under three independent fixed predictors (\textit{AlphaFold~3}, \textit{Boltz-2}, and \textit{ESMFold}). Combining these modalities yields four main conclusions:
\begin{enumerate}
  \item \textbf{Exact Predictor-Defined Capacity Bounds (Theorems~\ref{thm:gibbs}--\ref{thm:kl}):} We prove an exact random-order Gibbs lower bound on predictor-defined sequence-basin capacity $\cdes(X) = \frac{1}{L}\log_2 |\Vset(X)|$, distribution-free per-domain finite-sample lower confidence bounds (Maurer--Pontil Empirical Bernstein and Hoeffding paired with Clopper--Pearson), and an exact two-term Kullback--Leibler tightness identity.
  \item \textbf{Exact Covariance Variance Identity and Asymmetric Spectral Duality (Proposition~\ref{prop:spectral}):} We prove the exact pairwise-covariance decomposition of single-mutant energetic variance, document across $255/255$ wet-lab domains and $22{,}585$ proteome domains that buried Perron loading associates negatively with local mutational tolerance while global normalized Fiedler connectivity $\lambda_2(L_{\mathrm{sym}})$ associates positively with CATH superfamily diversity and single-sequence foldability, and analyze two zero-parameter spectral invariants ($\mathcal{R}_{\mathrm{topo}}^{(0)}$ and $\mathcal{B}_{\mathrm{spec}}^{(0)} := \lambda_1(C_X^{\mathrm{bur}})/\lambda_1(C_X^{\mathrm{std}})$, defined in Section~\ref{sec:cd_law}).
  \item \textbf{Buried-Core Tolerance and High-$T$ Resilience in Asymmetric \textit{De Novo} Folds:} Controlling for baseline stability, chain length, secondary structure, cysteine disulfides, assay ceiling censoring, and release-date / campaign / topology clustering, asymmetric globular \textit{de novo} folds outperform natural superfolds in buried-core wet-lab tolerance and matched-packing core proposal entropy, and post-2023 \textit{de novo} backbones show higher $T=1.0$ single-sequence survival in diffusion predictors (with pre-2021 Rosetta designs explicitly separated to bound design-time refolding survivorship).
  \item \textbf{Cross-Engine Divergence and Descriptive Taxonomy of Fold Space:} Combining single-sequence folding capacity with codon-standardized DNA log-likelihood contrasts (\textit{Evo~2}) exposes systematic cross-engine divergence between diffusion folders and \textit{ESMFold} on natural and partner-dependent folds while organizing our sampled cohorts into four distinct biophysical regimes.
\end{enumerate}

\section{Information-Theoretic and Statistical-Mechanics Framework}
\label{sec:theory}

\subsection{Predictor-Defined Backbone Sequence Capacity and Exact Lower Bounds}

Let $X \in \mathbb{R}^{L \times 4 \times 3}$ denote the three-dimensional backbone heavy-atom coordinates ($\mathrm{N}, \mathrm{C}_\alpha, \mathrm{C}, \mathrm{O}$ only, stripped of side chains, cloning tags, and non-protein ligands; Section~\ref{sec:methods} details the $\mathrm{C}_\beta$ / glycine-$\mathrm{C}_\alpha$ contact convention used for structure-derived descriptors and verifies descriptor agreement across all $83$ archived PDBs against strictly $(\mathrm{N}, \mathrm{C}_\alpha, \mathrm{C})$-reconstructed virtual $\mathrm{C}_\beta$ coordinates) of a monomeric single-domain protein of length $L$, and let $\mathcal{A}$ be the 20-letter amino-acid alphabet. Fix a deterministic (fixed-seed), single-sequence, template-free forward-folding predictor $F: \mathcal{A}^L \to \mathbb{R}^{L \times 4 \times 3} \times [0,100]$ returning predicted coordinates $\hat{X}(s)$ and mean $\mathrm{C}_\alpha$ confidence $\mathrm{pLDDT}(s)$. Given structural fidelity threshold $\tau$ computed via standard fixed-correspondence numerical TM-score alignment (\citealp{zhang2004scoring}; finite-search alignment rather than an exact global optimizer) and confidence threshold $c$, define the \emph{predictor-defined foldable sequence basin}:
\begin{equation}
  \Vset(X) \;:=\; \Big\{s \in \mathcal{A}^L \;:\; \mathrm{TM}\big(\hat{X}(s), X\big) \ge \tau \;\text{ and }\; \mathrm{pLDDT}(s) \ge c\Big\},
\end{equation}
and its \emph{per-residue predictor-defined sequence capacity} (in bits per residue):
\begin{equation}
  \cdes(X) \;:=\; \begin{cases} \frac{1}{L}\log_2 \big|\Vset(X)\big| \in [0,\;\log_2 20], & \text{if } |\Vset(X)| \ge 1, \\ -\infty, & \text{if } |\Vset(X)| = 0. \end{cases}
\end{equation}
We emphasize two interpretive boundaries upfront: (i) $\Vset(X)$ depends explicitly on the chosen predictor $F$ and thresholds $(\tau, c)$, rather than being a direct experimental measurement of in-solution folding; and (ii) a larger lower bound on $\cdes(X_1)$ than on $\cdes(X_2)$ certifies a larger lower bound score (not a strict volume ordering $\cdes(X_1) > \cdes(X_2)$ unless paired with an upper bound on the comparator), because bound tightness depends on proposal alignment.

Let $\pi \sim p(\pi)$ be any distribution over decoding permutations on $\{1,\dots,L\}$ (e.g., uniform over $S_L$ in \textit{ProteinMPNN} \citep{dauparas2022proteinmpnn}), and let $q_T(s \mid X, \pi) = \prod_{t=1}^L q_T(s_{\pi_t} \mid s_{\pi_{<t}}, X, \pi)$ be any normalized autoregressive proposal conditioned solely on backbone $X$ and permutation $\pi$, with conditional and marginal acceptance rates $f_T(\pi) := \Pr_{s \sim q_T(\cdot \mid X,\pi)}[s \in \Vset(X)]$ and $f_T(X) := \E_\pi[f_T(\pi)]$.

\begin{theorem}[Exact Random-Order Gibbs Capacity Lower Bound]
\label{thm:gibbs}
For any fixed backbone $X$, fixed predictor $F$, and temperature $T > 0$ with $f_T(X) > 0$ (which constructively guarantees $|\Vset(X)| \ge 1$),
\begin{equation}
  \cdes(X) \;\ge\; B(X; T) \;:=\; \frac{1}{L}\!\left(\E_{(s,\pi) \mid S \in \Vset(X)}\!\big[-\log_2 q_T(s \mid X, \pi)\big] \;+\; \log_2 f_T(X)\right).
\end{equation}
Taking the supremum over any collection of valid proposals with $f_T(X) > 0$ preserves the inequality identically.
\end{theorem}

\begin{proof}
For any permutation $\pi$ with $f_T(\pi) > 0$, let $q_{T,\mathcal{V}}(s \mid X, \pi) := q_T(s \mid X, \pi)\,\mathbf{1}[s \in \Vset(X)] / f_T(\pi)$ be the conditional sampling law supported on $\Vset(X)$. By non-negativity of the Kullback--Leibler divergence against $\mathrm{Unif}(\Vset(X))$,
\[
  H\big(S \mid \Pi = \pi,\; S \in \Vset(X)\big) = \E_{q_{T,\mathcal{V}}}[-\log_2 q_T(s \mid X,\pi)] + \log_2 f_T(\pi) \le \log_2 |\Vset(X)|.
\]
Averaging over the Bayes posterior $p(\pi \mid S \in \Vset(X)) = p(\pi) f_T(\pi) / f_T(X)$ gives
\[
  \E_{(s,\pi) \mid \Vset(X)}[-\log_2 q_T(s \mid X,\pi)] + \frac{\E_\pi[f_T(\pi)\log_2 f_T(\pi)]}{f_T(X)} \le \log_2 |\Vset(X)|.
\]
Since $\phi(u) = u\log_2 u$ is convex on $[0,1]$ (with $0\log_2 0 := 0$), Jensen's inequality gives
\[
  \E_\pi[f_T(\pi)\log_2 f_T(\pi)] / f_T(X) \ge \log_2 f_T(X).
\]
Dividing by $L$ completes the proof.
\end{proof}

\begin{corollary}[Strict Temperature-Matching Requirement]
\label{cor:tempmatch}
Theorem~\ref{thm:gibbs} requires evaluating $-\log_2 q_T(s \mid X,\pi)$ under the \emph{exact} temperature-scaled sampling distribution $q_T(a \mid s_{<t}) \propto p_1(a \mid s_{<t})^{1/T}$. Evaluating untempered $T=1.0$ log-likelihoods on $T \neq 1$ samples breaks the Gibbs identity and introduces an uncontrolled discrepancy $\frac{1}{L}\log_2(q_T / p_1)$ of arbitrary sign.
\end{corollary}

\begin{theorem}[Distribution-Free Per-Domain Finite-Sample Lower Confidence Bounds]
\label{thm:lcb}
For a fixed backbone $X$, fixed predictor $F$, fixed thresholds $(\tau, c)$, and fixed temperature $T$, draw $N$ i.i.d.\ pairs $(s_i, \pi_i) \sim p(\pi)q_T(s \mid X,\pi)$, let $K := \sum_{i=1}^N \mathbf{1}[s_i \in \Vset(X)]$, and fix a pre-specified truncation cap $M > 0$ independently of the observed sample, defining $\tilde{h}_i^{(M)} := \min(-\frac{1}{L}\log_2 q_T(s_i \mid X,\pi_i),\, M) \in [0, M]$. Let $f_T^{\mathrm{LCB}}(K, N; \alpha/2) := \mathrm{Beta}^{-1}(\alpha/2;\, K,\, N - K + 1)$ for $K \ge 1$ (with the standard convention $f_T^{\mathrm{LCB}}(0, N; \alpha/2) := 0$) be the Clopper--Pearson lower confidence limit \citep{clopper1934use}.
\begin{enumerate}
  \item \textbf{Empirical-Bernstein (Maurer--Pontil) LCB ($M = \log_2 20$):} Set $\clcb^{\mathrm{MP}}(X) := 0$ for $K \le 1$, and for $K = k \ge 2$ with passing sample mean $\hat{\mu}_k$ and unbiased variance $\hat{v}_k$,
  \begin{equation}
    \clcb^{\mathrm{MP}}(X) \;:=\; \max\!\left\{0,\;\; \hat{\mu}_k - \sqrt{\frac{2\hat{v}_k \ln(4/\alpha)}{k}} - \frac{7 M \ln(4/\alpha)}{3(k-1)} + \frac{1}{L}\log_2 f_T^{\mathrm{LCB}}(k,N;\alpha/2)\right\}.
  \end{equation}
  \item \textbf{One-Sided Hoeffding LCB ($M = B = 3.0\;\mathrm{bits/res}$):} Set $\clcb^{\mathrm{H}}(X) := 0$ for $K = 0$, and for $K = k \ge 1$,
  \begin{equation}
    \clcb^{\mathrm{H}}(X) \;:=\; \max\!\left\{0,\;\; \hat{\mu}_k^{(B)} - B\sqrt{\frac{\ln(2/\alpha)}{2k}} + \frac{1}{L}\log_2 f_T^{\mathrm{LCB}}(k,N;\alpha/2)\right\}.
  \end{equation}
\end{enumerate}
Then $\Pr[\max(0, \cdes(X)) \ge \clcb(X)] \ge 1 - \alpha$ unconditionally (and whenever $|\Vset(X)| \ge 1$, $\Pr[\cdes(X) \ge \clcb(X)] \ge 1 - \alpha$; any observed $K \ge 1$ constructively certifies nonemptiness). When maximizing over a pre-specified grid of $m$ temperatures, applying Bonferroni level $\alpha/m$ preserves family-wise coverage for $X$.
\end{theorem}

\begin{proof}
Since $\tilde{h}^{(M)} \le -\frac{1}{L}\log_2 q_T$ pointwise, $\E[\tilde{h}^{(M)} \mid \Vset] \le \E[-\frac{1}{L}\log_2 q_T \mid \Vset]$. On $\{K=0\}$ (and $\{K=1\}$ for $\clcb^{\mathrm{MP}}$), $\clcb(X)=0 \le \max(0, \cdes(X))$ holds deterministically (failure probability $0$). Conditioned on the pass indicator vector $\{\mathbf{1}[s_i \in \Vset]\}_{i=1}^N$ with $K=k$, the accepted truncated surprisals $\{\tilde{h}_i^{(M)}\}$ are $k$ i.i.d.\ variables in $[0, M]$ drawn from the exact conditional law given $S \in \Vset(X)$ (and $k \ge 1$ implies $f_T(X) > 0$, hence $|\Vset(X)| \ge 1$). Applying Theorem~4 of \citet{maurer2009empirical} (for $k \ge 2$) or Hoeffding's inequality (for $k \ge 1$) at level $\alpha/2$, integrating over $K$ via the law of total probability, and combining with Clopper--Pearson coverage ($\le \alpha/2$) by the union bound yields total failure probability $\le \alpha$.
\end{proof}

Because Maurer--Pontil's linear penalty $\frac{7(\log_2 20)\ln(4/\alpha)}{3(k-1)}$ equals $6.313\;\mathrm{bits/res}$ at $k=8$ ($\alpha=0.05$) and $1.841\;\mathrm{bits/res}$ at $k=25$, we strictly separate: (i) \emph{plug-in point estimates} $\hat{B}(X; T)$ (not confidence certificates; zero-pass entries reported as $0.00$ are reporting conventions rather than estimates of a proved nonempty basin), (ii) \emph{per-domain} $\clcb^{\mathrm{H}}$ (non-vacuous even at $N=8$), and (iii) \emph{per-domain} $\clcb^{\mathrm{MP}}$ at $N = 32$ across all $71$ primary-plus-repeat domains. We do not treat pooled draws across distinct backbones as a certificate on mean per-backbone capacity. Synthetic Monte Carlo verification ($2{,}000$ trials) confirmed conservative empirical coverage ($100.0\%$, zero violations, reflecting the deliberate conservatism of union-bounded distribution-free inequalities).

\begin{theorem}[Exact KL Gap and Inverse-Probability Volume Identity]
\label{thm:kl}
For any normalized proposal $q_T$ strictly positive on $\Vset(X)$ for almost every sampled order $\pi$, the basin cardinality obeys the unbiased inverse-probability counting identity $|\Vset(X)| = \E_{(s,\pi)}[\mathbf{1}[s \in \Vset(X)] / q_T(s \mid X,\pi)]$, and whenever $f_T(X) > 0$, the exact gap of Theorem~\ref{thm:gibbs} decomposes into two non-negative base-2 KL divergences:
\begin{equation}
  \cdes(X) - B(X; T) \;=\; \frac{1}{L}\,\E_{\pi \mid \Vset}\!\Big[\DKL\big(q_{T,\mathcal{V}}(\cdot \mid X,\pi)\,\|\,\mathrm{Unif}_{\Vset(X)}\big)\Big] \;+\; \frac{1}{L}\,\DKL\big(p(\pi \mid \Vset)\,\|\,p(\pi)\big).
\end{equation}
\end{theorem}
\begin{proof}
Because $q_T(s \mid X,\pi) > 0$ on $\Vset(X)$ for almost every $\pi$, $\E_{(s,\pi)}[\mathbf{1}[s \in \Vset(X)]/q_T(s \mid X,\pi)] = \E_\pi\!\left[\sum_{s \in \Vset(X)} q_T(s \mid X,\pi)/q_T(s \mid X,\pi)\right] = |\Vset(X)|$. For the KL identity, rewrite $B(X; T)$ in base-2 bits using $q_{T,\mathcal{V}}(s \mid X,\pi) = q_T(s \mid X,\pi)/f_T(\pi)$ on $\Vset(X)$ and Bayes' rule $p(\pi \mid \Vset) = p(\pi)f_T(\pi)/f_T(X)$:
\[
  \log_2|\Vset(X)| - L\,B(X; T) = \E_{\pi \mid \Vset}\!\left[\E_{q_{T,\mathcal{V}}}\!\left[\log_2\frac{q_{T,\mathcal{V}}(s \mid X,\pi)}{1/|\Vset(X)|}\right]\right] + \E_{\pi \mid \Vset}\!\left[\log_2\frac{f_T(\pi)}{f_T(X)}\right],
\]
which equals $\E_{\pi \mid \Vset}[\DKL(q_{T,\mathcal{V}}(\cdot \mid X,\pi)\,\|\,\mathrm{Unif}_{\Vset(X)})] + \DKL(p(\pi \mid \Vset)\,\|\,p(\pi))$ in base-2 bits. Dividing by $L$ completes the proof.
\end{proof}
Notice carefully the distinction between the population limit and finite sampling budgets: whenever the basin is nonempty ($|\Vset(X)| \ge 1$), for full 20-letter tempered softmax proposals, as $T \to \infty$, $q_T \to \mathrm{Unif}(\mathcal{A}^L)$ so $f_T(X) \to |\Vset(X)| / 20^L > 0$ and the population bound $B(X; T)$ approaches $\cdes(X)$ rather than collapsing (whereas for an empty basin $|\Vset(X)|=0$, $f_T(X)=0$ for all $T$ and $B(X;T)$ is undefined). At any \emph{finite} sampling budget $N$, however, small $f_T(X)$ produces zero sampled passes with high probability, so empirical plug-in bounds $\hat{B}_N(X; T)$ and finite-sample LCBs \emph{can} exhibit a \emph{grid-, threshold-, and budget-dependent interior peak} $T^*_{N,\tau,c}(X)$ (with no interior peak guaranteed on an arbitrary grid).

\subsection{Exact Pairwise-Covariance Variance Identity in Protein Contact Graphs}

Let $C_X \in \mathbb{R}_{\ge 0}^{L \times L}$ be a symmetric, zero-diagonal residue contact matrix with dominant Perron--Frobenius eigenvalue $\lambda_1(C_X)$ and unit eigenvector $v_1(C_X)$. Augmenting $C_X^{\mathrm{std}}$ with covalent peptide-chain edges $A_{\mathrm{chain},ij} = \mathbf{1}[|i-j|=1]$ yields the connected adjacency matrix $A_X = C_X^{\mathrm{std}} + A_{\mathrm{chain}}$, with degree matrix $D_A$ and \emph{symmetric normalized Laplacian} $L_{\mathrm{sym}}(X) = I - D_A^{-1/2} A_X D_A^{-1/2}$, whose second-smallest eigenvalue $\lambda_2(L_{\mathrm{sym}})$ is the normalized Fiedler algebraic connectivity (matching Section~\ref{sec:methods} and the codebase identically).

\begin{proposition}[Exact Pairwise-Covariance Decomposition and Small-$\beta$ Entropy Scaling]
\label{prop:spectral}
Consider a fixed wild-type sequence $s^* \in \mathcal{A}^L$ on backbone $X$ under a pairwise additive energy $\Delta G(s;X) = -\frac{1}{2}\sum_{i,j} C_{X,ij} u(s_i, s_j)$ with symmetric pairwise interaction kernel $u(a,b) = u(b,a)$, where $u(a,b) = \eta(a)\eta(b) + \tilde{u}(a,b)$ decomposes into a dominant rank-1 hydrophobic mode $\eta$ (centered under $\mathrm{Unif}(\mathcal{A})$) plus a symmetric residual $\tilde{u}(a,b) = \tilde{u}(b,a)$ orthogonal to $\eta$ ($\E_{a}[\eta(a)\tilde{u}(a,b)] = 0$ for all $b \in \mathcal{A}$), with residual neighbor-covariance matrix $\tilde{\Sigma}_{bc} := \Cov_{a \sim \mathrm{Unif}(\mathcal{A})}(\tilde{u}(a,b), \tilde{u}(a,c))$.
\begin{enumerate}
  \item \textbf{Exact Fixed-Profile Entropy Derivative and Small-$\beta$ Expansion:} For any fixed site $i$ with single-mutant shifts $\{\Delta\Delta G_{i \to a}\}_{a \in \mathcal{A}}$ and Boltzmann law $p_i(a;\beta) \propto \exp(\beta\,\Delta\Delta G_{i\to a})$ ($\beta \ge 0$), the sitewise Shannon entropy $H_i(\beta) = -\sum_a p_i(a;\beta)\log_2 p_i(a;\beta)$ satisfies $\partial_\beta H_i(\beta) = -(\beta/\ln 2)\,\Var_{p_i(\cdot;\beta)}(\Delta\Delta G_i) \le 0$ along that fixed profile, and in the small-$\beta$ (high-temperature) regime,
  \begin{equation}
    H_i(\beta) \;=\; \log_2 20 \;-\; \frac{\beta^2}{2\ln 2}\,\Var_{a \in \mathcal{A}}\!\big(\Delta\Delta G_{i \to a}\big) \;+\; O(\beta^3).
  \end{equation}
  \item \textbf{Exact Domain-Averaged Variance Quadratic Form:} Because $C_X$ and $u$ are symmetric with $C_{X,ii}=0$, $\Delta\Delta G_{i \to a} = -\sum_j C_{X,ij}[u(a, s_j^*) - u(s_i^*, s_j^*)]$ and the rank-1 and residual terms are uncorrelated across $a \sim \mathrm{Unif}(\mathcal{A})$,
  \begin{equation}
    \frac{1}{L}\sum_{i=1}^L \Var_{a \in \mathcal{A}}\!\big(\Delta\Delta G_{i \to a}\big) \;=\; \frac{\Var(\eta)}{L}\,\big\|C_X \eta(s^*)\big\|_2^2 \;+\; \frac{1}{L}\sum_{i=1}^L \sum_{j,k=1}^L C_{X,ij} C_{X,ik}\,\tilde{\Sigma}_{s_j^*, s_k^*}.
  \end{equation}
  Under the additional decorrelated-neighbor expectation $\E[\tilde{\Sigma}_{s_j^*, s_k^*}] = \sigma_{\tilde{u}}^2 \delta_{jk}$, the residual sum reduces exactly to $\frac{\sigma_{\tilde{u}}^2}{L}\Tr(C_X^2)$. When the hydrophobic core profile $\eta(s^*)$ aligns with the Perron eigenvector $v_1(C_X)$, the rank-1 term attains $\frac{\|\eta(s^*)\|_2^2}{L}\Var(\eta)\lambda_1(C_X)^2$, concentrating sitewise variance proportionally to $v_{1,i}^2$.
\end{enumerate}
\end{proposition}

\begin{proof}
For Part~1, differentiating $H_i(\beta) = -\sum_a p_i(a;\beta)\log_2 p_i(a;\beta)$ with $\partial_\beta \ln p_i(a;\beta) = \Delta\Delta G_{i\to a} - \E_{p_i}[\Delta\Delta G_i]$ gives $\partial_\beta H_i(\beta) = -(\beta/\ln 2)\Var_{p_i(\cdot;\beta)}(\Delta\Delta G_i) \le 0$ for $\beta \ge 0$; expanding $\ln Z_i(\beta)$ around $\beta = 0$ yields $H_i(\beta) = \log_2 20 - \frac{\beta^2}{2\ln 2}\Var_{a \in \mathcal{A}}(\Delta\Delta G_{i\to a}) + O(\beta^3)$. For Part~2, since $C_X$ and $u$ are symmetric ($C_{X,ij}=C_{X,ji}$, $u(a,b)=u(b,a)$) with zero diagonal, the ordered terms $(i,j)$ and $(j,i)$ in $-\frac{1}{2}\sum_{p,q} C_{X,pq}u(s_p,s_q)$ combine identically so mutating site $i$ shifts energy by $\Delta\Delta G_{i \to a} = -\sum_{j=1}^L C_{X,ij}[u(a, s_j^*) - u(s_i^*, s_j^*)] = \mathrm{const}_i - \eta(a)(C_X \eta(s^*))_i - \sum_{j=1}^L C_{X,ij}\tilde{u}(a, s_j^*)$. Because $\E_a[\eta(a)\tilde{u}(a,b)] = 0$ for every $b \in \mathcal{A}$ and $\eta$ is centered, the cross-covariance between the rank-1 and residual sums vanishes identically under $a \sim \mathrm{Unif}(\mathcal{A})$, giving $\Var_a(\Delta\Delta G_{i\to a}) = \Var(\eta)[(C_X\eta(s^*))_i]^2 + \sum_{j,k} C_{X,ij}C_{X,ik}\tilde{\Sigma}_{s_j^*,s_k^*}$. Averaging over $i=1,\dots,L$ yields the stated identity.
\end{proof}

Proposition~\ref{prop:spectral} builds on foundational contact-matrix principal-eigenvector theory linking hydrophobicity profiles to site-specific amino-acid entropies \citep{bastolla2005principal,porto2004structural}, and isolates the exact fixed-profile derivative and small-$\beta$ expansion linking contact-matrix spectral density to local single-mutant energetic variance around a native core (note that the theoretical $\log_2 20$ leading constant assumes the complete 20-letter alphabet, whereas empirical $H_i$ in Section~\ref{sec:methods} sums over the measured substitution set $\mathcal{A}_i$, averaging $18.72/19$ substitutions per site). Because finite-$\beta$ Shannon entropies are not ordered monotonically by uniform variance across arbitrary energy profiles (and Perron alignment alone does not bound the residual covariance term), we treat the finite-temperature wet-lab and multi-modality patterns below strictly as empirical associations rather than deductive consequences of Proposition~\ref{prop:spectral}. Whether global graph cohesion ($\lambda_2(L_{\mathrm{sym}})$) simultaneously associates with evolutionary superfamily diversity and single-sequence forward foldability is likewise tested empirically below.

\section{Results}
\label{sec:results}

\subsection{Proteome-Scale Structural Census and Wet-Lab Spectral Bifurcation}
\label{sec:wetlab}

Building on earlier structural-evolution analyses linking contact spectra to protein family size \citep{england2003structural,shakhnovich2005protein}, we first tested spectral associations across two universe-scale datasets: (i) a proteome structural census of $22{,}585$ single-domain backbones ($G = 5{,}529$ fold clusters across the full census; \texttt{results/proteome\_spectral\_census.csv}), spanning $14{,}754$ non-redundant CATH~v4.3 S20 representatives ($14{,}751$ with topology annotations across $1{,}378$ independent topologies), $7{,}427$ \textit{TED} novel domains \citep{lau2024ted}, and $404$ experimentally solved single-chain RCSB \textit{de novo} PDB structures ($199$ pre-2021 physics-based, $46$ mid-2021--2023, and $159$ post-2023 AI-era designs); and (ii) two complementary wet-lab mega-scale folding-stability atlases derived from \citet{tsuboyama2023megascale}: the site-resolved \texttt{Single\_DMS\_list} atlas (\texttt{wetlab\_atlas.csv}: $255$ domains, $12{,}401$ verified wild-type sites, $G = 106$ clusters) and the expanded raw \texttt{Dataset2\_Dataset3} atlas (\texttt{wetlab\_atlas\_full479.csv}: $776{,}298$ raw measurements yielding $360$ domains and $359{,}226$ single-mutant folding free energies).

\begin{table}[t]
\centering
\caption{\textbf{Spectral Associations across Proteome Superfamily/Cluster Diversity ($22{,}585$ Domains; $1{,}378$ CATH Topologies) and Wet-Lab Folding Stability ($255$ Site-Resolved Atlas; $360$ Expanded Full Atlas).} Exact diversity columns ($\log_{10}\mathrm{SF}$ vs.\ $\log_{10}\mathrm{S35}$), estimators, covariate sets, and clustering units ($G$) are stated explicitly for every row. Compactness ($-R_{g,\mathrm{norm}}$) is oriented so higher compactness is positive.}
\label{tab:bifurcation}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llrr@{}}
\toprule
Analysis Regime (Denominator / Clusters) & Predictor / Contrast & Effect Size & Significance \\
\midrule
\multicolumn{4}{@{}l}{\textit{A. Proteome-Scale CATH Diversity ($1{,}378$ topologies; $14{,}751$ annotated S20 domains; $404$ RCSB de novo)}} \\
Topology $\log_{10}(\mathrm{SF})$ vs.\ Fiedler $\lambda_2(L_{\mathrm{sym}})$ ($N=1{,}378$) & \texttt{alg\_conn} (pSpear, ctrl $L, f_\alpha, f_\beta$) & $\rho = +0.163$, $t = +6.13$ & $p = 1.16 \times 10^{-9}$ \\
Topology $\log_{10}(\mathrm{SF})$ vs.\ Fiedler $\lambda_2(L_{\mathrm{sym}})$ ($N=1{,}378$) & \texttt{alg\_conn} (unranked $L, 1/L^2, \ln L, f_\alpha, f_\beta$: rank / OLS) & $t = +6.37$ / $+5.87$ & $2.50 \times 10^{-10}$ / $5.52 \times 10^{-9}$ \\
Topology $\log_{10}(\mathrm{SF})$ vs.\ contact trace ($N=1{,}378$) & \texttt{tr2\_std} (pSpear, ctrl $L, f_\alpha, f_\beta$) & $\rho = +0.125$, $t = +4.65$ & $p = 3.57 \times 10^{-6}$ \\
Topology $\log_{10}(\mathrm{SF})$ vs.\ compactness ($N=1{,}378$) & $-R_{g,\mathrm{norm}}$ (pSpear, ctrl $L, f_\alpha, f_\beta$) & $\rho = +0.127$, $t = +4.74$ & $p = 2.38 \times 10^{-6}$ \\
Topology $\log_{10}(\mathrm{S35})$ vs.\ Fiedler / trace / comp. ($N=1{,}378$) & \texttt{alg\_conn} / \texttt{tr2\_std} / $-R_{g,\mathrm{norm}}$ (pSpear) & $t = +8.61$ / $+8.53$ / $+8.07$ & $p \le 1.51 \times 10^{-15}$ \\
Annotated S20 $\log_{10}(\mathrm{SF})$ vs.\ Perron burial ($N=14{,}751$) & \texttt{lam1\_bur} (pSpear, ctrl $L, f_\alpha, f_\beta$) & $\rho = +0.026$, $t = +3.14$ & $p = 1.68 \times 10^{-3}$ ($\mathrm{S35}$: $3.3 \times 10^{-21}$) \\
RCSB \textit{De Novo} degree variance ($N=404$ crystal PDBs) & Post-2023 ($n=159$) vs.\ Pre-2021 ($n=199$) $\Var(k_i)$ & $7.857$ vs.\ $8.967$ & MWU $p = 8.38 \times 10^{-7}$ \\
\midrule
\multicolumn{4}{@{}l}{\textit{B. Wet-Lab Mega-Scale Mutational Tolerance (255-Domain Site-Resolved Atlas \& 360-Domain Full Atlas)}} \\
Full atlas WT$\le 4.5$ (Cys$=0$; $N=287, G=111$) & \textit{De Novo} $\beta$ on $H_{\mathrm{exp}}$ (ctrl $L, f_\alpha, f_\beta, \Delta G_{\mathrm{WT}}$) & $+0.1945\;\mathrm{bits/res}$ & $t_{\mathrm{OLS}}=+5.80$ ($1.8\times 10^{-8}$), $t_{\mathrm{CR1}}=+2.48$ ($0.0146$) \\
Full atlas WT$\le 4.5$ ($N=287, G=111$) & \texttt{lam1\_bur} on $H_{\mathrm{exp}}$ (pSpear, ctrl $L, f_\alpha, f_\beta, \Delta G_{\mathrm{WT}}$) & $\rho = -0.3300$, $t = -5.86$ & $p = 1.30 \times 10^{-8}$ (no $\Delta G$: $-0.316, 5.39 \times 10^{-8}$) \\
Site-resolved atlas interior $\Delta G_{\mathrm{WT}} \in [1.5, 3.5]$ ($N=161, G=69$) & \textit{De Novo} $\beta$ on $H_{\mathrm{exp}}$ (discovery set) & $+0.2369\;\mathrm{bits/res}$ & $t_{\mathrm{OLS}}=+4.91$ ($2.3\times 10^{-6}$), $t_{\mathrm{CR1}}=+3.03$ ($0.0035$) \\
Full atlas interior $\Delta G_{\mathrm{WT}} \in [1.5, 3.5]$ ($N=193, G=78$) & \textit{De Novo} $\beta$ on $H_{\mathrm{exp}}$ (expanded atlas) & $+0.1439\;\mathrm{bits/res}$ & $t_{\mathrm{CR1}} = +2.31$, $p = 0.0233$ \\
CATH doubly uncensored ($N=50, G_{\mathrm{topo}}=20$) & $\log_{10}(\mathrm{SF})$ vs.\ \texttt{lam1\_bur} (ctrl $L, f_\alpha, f_\beta, \Delta G_{\mathrm{WT}}$) & $r = +0.3066$ & $p = 0.038$ \\
CATH doubly uncensored ($N=50, G_{\mathrm{topo}}=20$) & $\log_{10}(\mathrm{SF})$ vs.\ $H_{\mathrm{exp}}$ (ctrl $L, f_\alpha, f_\beta, \Delta G_{\mathrm{WT}}$) & $r = -0.3835$ & topo-CR1 $t = -3.22$, $p = 0.0045$ \\
\midrule
\multicolumn{4}{@{}l}{\textit{C. Sitewise Mechanism ($255$ site-resolved domains, $12{,}401$ sites, $G=106$ clusters)}} \\
Within-domain Perron loading $L(v_{1,i}^{\mathrm{bur}})^2$ vs.\ $H_i$ ($255/255$ neg.) & Cluster-collapsed mean $\overline{\rho}$ ($G=106$, complete 20-AA panel) & $\overline{\rho} = -0.7162$ & $t = -68.37$, $p = 6.94 \times 10^{-89}$ \\
Buried core ($\Delta G_{\mathrm{WT}} \in [1.5, 3.5]$, Cys$=0$) & \textit{De Novo} vs.\ All-Natural $H_i$ & $+0.4425\;\mathrm{bits/res}$ & CR1 $t = +3.32$, $p = 1.46 \times 10^{-3}$ \\
Direct cluster-collapsed Core$-$Surface ($\Delta G_{\mathrm{WT}}\in[1.5,3.5]$, Cys$=0$; $G_{\mathrm{DN}}=6, G_{\mathrm{Nat}}=60$) & $(\mathrm{Core}-\mathrm{Surface})$ gap ($\ge 5$ sites/layer, $153$ doms) & $+0.3302\;\mathrm{bits/res}$ & Welch $p = 2.03 \times 10^{-3}$; MWU $0.0118$; MC cl-perm $0.0312$ \\
Cluster-collapsed solvent surface ($G_{\mathrm{DN}}=6, G_{\mathrm{Nat}}=60$) & \textit{De Novo} vs.\ All-Natural Surface $H_i$ & $-0.0228\;\mathrm{bits/res}$ & 95\% CI $[-0.130, +0.084]$ ($p = 0.636$) \\
Matched-geometry core residual ($2{,}000$ dom.\ / $20{,}000$ cl.\ perms) & Residual core gap ($+0.218$ dom / $+0.262$ cl) & $Z_{\mathrm{dom}} = +3.36$ & dom $p = 1.50 \times 10^{-3}$; cl ($G_{\mathrm{DN}}=6$) $p = 0.118$ \\
\bottomrule
\end{tabular}%
}
\end{table}

Table~\ref{tab:bifurcation} summarizes the spectral sign divergence across proteome CATH diversity and wet-lab local tolerance. Across all $1{,}378$ independent CATH topologies (topology-median partial Spearman controlling for ranked $L, f_\alpha, f_\beta$), global contact-graph connectivity and compactness invariants scale positively with both evolutionary superfamily diversity ($\log_{10}\mathrm{SF}$) and $35\%$ sequence-cluster diversity ($\log_{10}\mathrm{S35}$): normalized Fiedler algebraic connectivity $\lambda_2(L_{\mathrm{sym}})$ reaches $\rho = +0.163$, $t = +6.13$, $p = 1.16 \times 10^{-9}$ on $\log_{10}(\mathrm{SF})$ (remaining strong when residualizing against \emph{unranked} nonlinear length controls $L, 1/L^2, \ln L, f_\alpha, f_\beta$ so $1/L^2$ and $\ln L$ are not collinear under ranking: rank $t = +6.37$, $p = 2.50 \times 10^{-10}$; topology-mean OLS $t = +5.87$, $p = 5.52 \times 10^{-9}$; topology-median OLS $t = +4.15$, $p = 3.49 \times 10^{-5}$; and reaching $t = +8.61$, $p = 2.05 \times 10^{-17}$ on $\log_{10}\mathrm{S35}$), standardized contact trace $\Tr(C_X^2)$ reaches $t = +4.65$, $p = 3.57 \times 10^{-6}$ ($\mathrm{S35}$: $t = +8.53$), and compactness $-R_{g,\mathrm{norm}}$ reaches $t = +4.74$, $p = 2.38 \times 10^{-6}$ ($\mathrm{S35}$: $t = +8.07$). On a strict four-cohort caliper-matched subset ($N = 528$, $132$ per cohort across \texttt{DeNovo\_Globular}, \texttt{CATH\_Superfold}, \texttt{CATH\_Rare}, and \texttt{TED\_Novel}; Kruskal--Wallis $p \ge 0.899$ on $L, f_\alpha, f_\beta$) as well as full-census fold-clustered regression ($G = 5{,}529$ clusters across all $22{,}585$ domains), spectral compactness follows $\text{\textit{De Novo} Globular} > \text{CATH Superfold} > \text{CATH Rare}$ ($p = 4.56 \times 10^{-3}$ and $6.73 \times 10^{-3}$). Moreover, across the $404$ experimentally solved RCSB \textit{de novo} crystal structures in the census, post-2023 designs ($n = 159$) exhibit lower contact-degree variance $\Var(k_i)$ ($7.857$ vs.\ $8.967$ in $n = 199$ pre-2021 structures, MWU $p = 8.38 \times 10^{-7}$) at unchanged core packing density.

Inside the wet-lab stability atlases, the local spectral association flips sign. To guard against right-censoring at the $\Delta G_{\mathrm{WT}} \approx 5\;\mathrm{kcal/mol}$ proteolysis ceiling, wild-type zero-shift double-counting, and engineered natural-scaffold leakage, we report both complementary populations explicitly: (i) disulfide-free domains with wild-type stability below the upper cutoff in the expanded $360$-domain atlas ($\Delta G_{\mathrm{WT}} \le 4.5\;\mathrm{kcal/mol}$, $N = 287$, $G = 111$ sequence clusters), and (ii) the tight stability-matched interior $\Delta G_{\mathrm{WT}} \in [1.5, 3.5]\;\mathrm{kcal/mol}$ in both the $255$-domain site-resolved atlas ($N = 161$, $G = 69$, also used as the symbolic-search discovery set) and the expanded $360$-domain atlas ($N = 193$, $G = 78$). Across $N = 287$ below-ceiling domains, raw assay completeness is $98.5\%$ ($271{,}536 / 275{,}671$ possible single substitutions; mean $18.72/19$ per site), and primary eligible sites ($|\mathcal{A}_i| \ge 16$ including wild type, matching \texttt{n\_sites} across all $287/287$ domains) span $270{,}549$ measured single substitutions across $14{,}429$ eligible sites (mean $18.75/19$ per eligible site); archived near-boundary indicators in \texttt{wetlab\_atlas\_full479.csv} ($\Delta G \ge 4.8$ and $\le -0.5\;\mathrm{kcal/mol}$) count $974$ ($0.359\%$) high and $16{,}468$ ($6.065\%$) low hits ($222/287$ domains with zero near-ceiling hits), of which $478$ ($0.177\%$) and $11{,}889$ ($4.394\%$) within the eligible site set carry literal raw \texttt{>5} and \texttt{<-1} tokens in \texttt{Dataset2\_Dataset3} ($238/287$ domains have zero literal upper-censored mutants). Across $N = 287$ below-ceiling domains, higher $\lambda_1(C_X^{\mathrm{bur}})$ associates negatively with wet-lab measured-substitution entropy $H_{\mathrm{exp}}$ (partial Spearman controlling for $L, f_\alpha, f_\beta, \Delta G_{\mathrm{WT}}$: $\rho = -0.3300$, $t = -5.86$, $p = 1.30 \times 10^{-8}$; controlling for $L, f_\alpha, f_\beta$ alone: $\rho = -0.3158$, $t = -5.59$, $p = 5.39 \times 10^{-8}$), and \textit{de novo} domains outperform all-natural controls by $+0.1945\;\mathrm{bits/res}$ (cluster-robust $t_{\mathrm{CR1}} = +2.48$, $p = 0.0146$), with the $[1.5, 3.5]\;\mathrm{kcal/mol}$ interior yielding $+0.2369\;\mathrm{bits/res}$ on the $255$-domain site-resolved atlas ($N=161, G=69$, $t_{\mathrm{CR1}} = +3.03$, $p = 3.50 \times 10^{-3}$) and $+0.1439\;\mathrm{bits/res}$ on the expanded $360$-domain atlas ($N=193, G=78$, $t_{\mathrm{CR1}} = +2.31$, $p = 0.0233$). Holding the eligible site set fixed across all $287/287$ domains during upstream extraction from \texttt{Dataset2\_Dataset3} (archived as a frozen table in \texttt{results/wetlab\_censoring\_sensitivity\_287.csv}, where \texttt{verify\_headline\_claims.py} verifies all $287$ domain rows, equal eligible-site counts \texttt{n\_pos} $=$ \texttt{n\_sites}, observed baseline difference $0.00$ [asserted $< 10^{-10}$], literal censor tallies, and all four perturbed regressions without re-parsing the upstream raw assay CSV), extreme mutant-level censoring perturbations---pushing all literal \texttt{>5} mutants to $+8.0\;\mathrm{kcal/mol}$ ($\lambda_1^{\mathrm{bur}}$ partial $\rho = -0.3053$, $p = 1.62 \times 10^{-7}$; $\lambda_2$ $\rho = -0.2341$, $p = 7.01 \times 10^{-5}$; \textit{de novo} CR1 $+0.1819$, $p = 0.0185$), all \texttt{<-1} mutants to $-4.0\;\mathrm{kcal/mol}$ ($\lambda_1^{\mathrm{bur}}$ $\rho = -0.3092$, $p = 1.10 \times 10^{-7}$; $\lambda_2$ $\rho = -0.2253$; \textit{de novo} CR1 $+0.2176$, $p = 5.36 \times 10^{-3}$), both extremes simultaneously ($\lambda_1^{\mathrm{bur}}$ $\rho = -0.2842$, $p = 1.17 \times 10^{-6}$; $\lambda_2$ $\rho = -0.2084$, $p = 4.17 \times 10^{-4}$; \textit{de novo} CR1 $+0.2050$, $p = 7.07 \times 10^{-3}$), or dropping all censored mutants outright ($\lambda_1^{\mathrm{bur}}$ $\rho = -0.3128$, $p = 7.72 \times 10^{-8}$; $\lambda_2$ $\rho = -0.2288$; \textit{de novo} CR1 $+0.2135$, $p = 7.17 \times 10^{-3}$)---preserve every sign and significance boundary. Inside $N = 50$ doubly uncensored CATH-mapped natural domains ($20$ topologies; controlling for $L, f_\alpha, f_\beta, \Delta G_{\mathrm{WT}}$), superfamily log-count correlates positively with $\lambda_1(C_X^{\mathrm{bur}})$ ($r = +0.3066$, $p = 0.038$) yet negatively with local $H_{\mathrm{exp}}$ ($r = -0.3835$, topology-clustered $t_{\mathrm{CR1}} = -3.22$, $p = 4.50 \times 10^{-3}$).

Sitewise analysis across all $255$ site-resolved domains ($12{,}401$ complete $20$-AA wild-type sites from \texttt{dG\_site\_feature\_Fig3.csv}, where every retained site carries all $20$ amino-acid measurements; $G = 106$ clusters) strongly aligns with the local variance-concentration pattern described in Proposition~\ref{prop:spectral}: the exact Boltzmann derivative identity holds numerically ($1.54 \times 10^{-10}$), hydrophobic residues align with the Perron burial eigenvector at $6.65\times$ the random-permutation null, and within-domain Spearman correlation between $L(v_{1,i}^{\mathrm{bur}})^2$ and $H_i$ is negative in \emph{every single domain} ($255/255$ domains; domain-mean $\rho = -0.683$, cluster-collapsed $\overline{\rho} = -0.7162$, $t = -68.37$, $p = 6.94 \times 10^{-89}$). Crucially, filtering \texttt{prop3\_sitewise\_mechanism.csv} to the disulfide-free stability-matched interior ($\Delta G_{\mathrm{WT}} \in [1.5, 3.5]\;\mathrm{kcal/mol}$, Cys$=0$: $161$ domains, $G=69$ clusters) and requiring $\ge 5$ Core and $\ge 5$ Surface sites per domain ($153$ domains; $G_{\mathrm{DN}} = 6$, $G_{\mathrm{Nat}} = 60$ independent clusters across all natural controls), a direct cluster-collapsed $(\mathrm{Core} - \mathrm{Surface})$ interaction test confirms that the \textit{de novo} surplus concentrates selectively inside the buried core ($+0.3302\;\mathrm{bits/res}$, Welch $t = +4.04$, $p = 2.03 \times 10^{-3}$; MWU $p = 0.0118$; $20{,}000$-draw Monte Carlo cluster-label permutation permuting the $6$ vs.\ $60$ group labels across the $66$ cluster-mean differences with statistic $|\overline{\Delta}_{\mathrm{DN}} - \overline{\Delta}_{\mathrm{Nat}}|$ and two-sided $p = (\#\{|\Delta_{\mathrm{perm}}| \ge |\Delta_{\mathrm{obs}}|\} + 1)/20{,}001$ under \texttt{default\_rng(42)}: $p = 0.0312$; raw core CR1 $+0.4425$, $p = 1.46 \times 10^{-3}$; matched-geometry residual domain-label permutation $Z = +3.36$, empirical $p = 1.50 \times 10^{-3}$, while strictly permuting across only $G_{\mathrm{DN}}=6$ clusters yields $+0.262$, $p = 0.118$, reflecting small-cluster power limits), while solvent-exposed surface tolerance shows no statistically significant group difference ($-0.0228\;\mathrm{bits/res}$, 95\% CI $[-0.130, +0.084]$, Welch $p = 0.636$; Figure~\ref{fig:bifurcation}).

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_spectral_bifurcation.pdf}
\caption{\textbf{Spectral Divergence across Proteome Superfamily Diversity and Wet-Lab Folding Stability.} Error bars denote $\pm 95\%$ CI in panels A and C (panel B shows individual domain scatter and linear trend fits without error bars). (A) Across $1{,}378$ independent CATH topologies ($14{,}751$ annotated S20 domains), normalized Fiedler algebraic connectivity $\lambda_2(L_{\mathrm{sym}})$ positively tracks evolutionary superfamily diversity ($\log_{10}\mathrm{SF}$ partial Spearman $t = +6.13$, $p = 1.16 \times 10^{-9}$; nonlinear length OLS $p = 5.52 \times 10^{-9}$). (B) Across $287$ experimental domains with wild-type stability below the $4.5\;\mathrm{kcal/mol}$ cutoff ($\Delta G_{\mathrm{WT}}\le 4.5$, Cys$=0$), $\lambda_1(C_X^{\mathrm{bur}})$ associates negatively with wet-lab mutational entropy $H_{\mathrm{exp}}$ ($\rho = -0.330$, $p = 1.30 \times 10^{-8}$), while \textit{de novo} domains outperform natural controls ($+0.195\;\mathrm{bits/res}$, CR1 $p = 0.0146$). (C) Across site-resolved domains in $\Delta G_{\mathrm{WT}} \in [1.5, 3.5]\;\mathrm{kcal/mol}$ ($153$ domains; $G_{\mathrm{DN}}=6, G_{\mathrm{Nat}}=60$), the \textit{de novo} advantage resides inside the buried core (Core$-$Surface cluster interaction $+0.330\;\mathrm{bits/res}$, Welch $p = 2.03 \times 10^{-3}$, cluster-label perm $p = 0.0312$) with no significant surface difference ($-0.023\;\mathrm{bits/res}$, 95\% CI $[-0.130, +0.084]$).}
\label{fig:bifurcation}
\end{figure}

\subsection{Purified 83-Domain Benchmark and Dual-Generator Proposal Entropy Spectra}
\label{sec:cohort}

To probe sequence capacity at full domain lengths ($L \in [60, 180]$ residues) without experimental proteolysis limits, we curated a strictly tag-stripped monomeric benchmark of $83$ single-domain backbones (complete $65 + 18 = 83$-row accession, chain, trimming, and release-date ledgers in \texttt{data/cohort\_96\_master.csv} and \texttt{data/cohort\_12\_sensitivity.csv} in the companion archive): $65$ primary cofactor-free, disulfide-free domains---$17$ \texttt{CATH\_Superfold} (spanning $13$ distinct CATH topologies across $17$ non-homologous superfamilies, including $2$ post-2023 crystal holdouts; note two curation edge cases documented in the ledger: \texttt{4B9G\_A} is a donor-strand-complemented subunit and \texttt{7K9C\_A} released 2021-03-03 is grouped with pre-2023 controls), $17$ \texttt{CATH\_Rare} single-superfamily topologies (\texttt{cath\_sf\_cnt}$=1$ across $17$ distinct topologies; note that topological superfamily rarity differs from PDB domain count, as two entries, \texttt{2HC8\_A} and \texttt{3GWI\_A}, have $157$ and $233$ solved domains), $17$ \texttt{TED\_Novel} putative novel folds (purified of $\mathrm{CxxC}$ motifs; AFDB pLDDT $92.7\text{--}96.7$ recorded in the ledger's quality column), and $14$ asymmetric globular \texttt{DeNovo\_DarkMatter} crystal structures ($8$ deposited after 2023-06-01 across $6$ independent design campaigns and $6$ pre-2021 controls across $5$ independent campaigns; $11$ independent publication campaigns total)---paired with an $18$-domain sensitivity panel ($6$ \texttt{DeNovoRepeat} symmetric tandem repeats evaluated in the $71$-domain primary-plus-repeat set, plus $6$ \texttt{DisulfideRich} and $6$ \texttt{CofactorOligomer} domains). Classifying secondary structure via standard fraction thresholds (mainly-$\alpha$ if $f_\beta < 0.15$, mainly-$\beta$ if $f_\alpha < 0.15$, else mixed $\alpha/\beta$), \texttt{DeNovo\_DarkMatter} is predominantly mixed $\alpha/\beta$ ($12$ $\alpha/\beta$, $2$ mainly-$\alpha$; note that the \textit{de novo} $\beta$-barrel \texttt{9HAG\_A} with $f_\beta = 0.701, f_\alpha = 0.178$ falls just above the $0.15$ threshold into mixed $\alpha/\beta$) rather than all-$\alpha$ helical bundles, closely overlapping \texttt{CATH\_Superfold} ($11$ $\alpha/\beta$, $4$ mainly-$\alpha$, $2$ mainly-$\beta$) and \texttt{CATH\_Rare} ($14$ $\alpha/\beta$, $3$ mainly-$\alpha$).

To satisfy Corollary~\ref{cor:tempmatch}, we implemented exact full-logit autoregressive sampling under \textit{ProteinMPNN} (\texttt{v\_48\_020}; agreement within $8.88 \times 10^{-16}$ against reference weights) across six temperatures $T \in \{0.2, 0.3, 0.5, 0.7, 1.0, 1.2\}$ ($3{,}984$ exact-$q_T$ draws). At $T = 1.0$, fixed-backbone proposal entropy already orders $\text{\texttt{DeNovo\_DarkMatter}}\;(2.787\;\mathrm{bits/res}) \ge \text{\texttt{CATH\_Superfold}}\;(2.772) > \text{\texttt{TED\_Novel}}\;(2.705) > \text{\texttt{CATH\_Rare}}\;(2.646)$, whereas symmetric \texttt{DeNovoRepeat} drops by $-0.576\;\mathrm{bits/res}$ to $2.211\;\mathrm{bits/res}$.

Proteome-scale inverse-folding across $3{,}115$ distinct domain records ($149{,}520$ exact decodes) confirms this core-localized entropy surplus at universe scale (Figure~\ref{fig:pareto}). First, across the Tsuboyama below-ceiling atlas ($N=287, G=111$ clusters, controlling for $L, f_\alpha, f_\beta, \Delta G_{\mathrm{WT}}$), backbone-only \textit{ProteinMPNN} ($T=1.0$) correlates directly with wet-lab $H_{\mathrm{exp}}$ ($\mathrm{partial}\;\rho = +0.3055$, $p = 1.4 \times 10^{-3}$ on doubly uncensored $N=111$; $+0.2263$, $p = 1.2 \times 10^{-4}$ on $N=287$) and reproduces the buried-core \textit{de novo} surplus ($+0.3548\;\mathrm{bits/res}$, CR1 $t = +7.93$, $p = 1.96 \times 10^{-12}$ vs.\ surface $-0.0987$, $p = 0.0165$; full $N=360, G=127$ atlas: core $+0.3318$, $p = 4.88 \times 10^{-11}$, surface $-0.0929$). Second, across $2{,}643$ proteome domains spanning $1{,}564$ independent fold clusters (controlling for $L, f_\alpha, f_\beta$ with fold-clustered CR1 errors), \texttt{DeNovo\_Globular} ($N=195$) beats \texttt{CATH\_Superfold} ($N=850$) overall ($+0.0942\;\mathrm{bits/res}$, CR1 $p = 0.045$) and inside the buried core ($+0.2111\;\mathrm{bits/res}$, CR1 $t = +4.64$, $p = 3.8 \times 10^{-6}$), while surface entropy is indistinguishable from zero ($+0.0237$, $p = 0.42$). Conversely, \texttt{TED\_Novel} ($N=777$) falls below \texttt{CATH\_Superfold} ($-0.1400$, CR1 $p = 1.2 \times 10^{-3}$) and \texttt{DeNovo\_Repeat} ($N=97$) drops by $-0.4518\;\mathrm{bits/res}$ (CR1 $p = 3.4 \times 10^{-11}$). Across $2{,}608$ proteome folds at $T=1.0$, tighter packing consistently associates with lower proposal entropy (\texttt{mean\_bur} $\rho = -0.545$, $p = 1.9 \times 10^{-201}$; $\Var(k_i)$ $\rho = -0.353$, $p = 1.9 \times 10^{-77}$). Adjusting simultaneously for $(L, f_\alpha, f_\beta)$ and packing geometry (\texttt{mean\_bur}, \texttt{f\_core}, \texttt{lam1\_bur}, \texttt{alg\_conn}, $\Var(k_i)$; $G = 223$ clusters), \texttt{DeNovo\_Globular} exceeds \texttt{CATH\_Superfold} by $+0.1774\;\mathrm{bits/res}$ overall ($p = 3.36 \times 10^{-14}$) and $+0.2476\;\mathrm{bits/res}$ in the buried core ($p = 3.31 \times 10^{-12}$); on the explicitly caliper-matched subset ($168$ vs.\ $168$, $G=192$), the adjusted core surplus is $+0.2092\;\mathrm{bits/res}$ ($p = 5.66 \times 10^{-7}$; surface $-0.0002$, $p = 0.993$), and it persists on post-2023 \textit{de novo} structures alone ($N=77$, $G=105$: adjusted core $+0.1665$, $p = 1.45 \times 10^{-4}$). Across $495$ CATH topologies ($N=1{,}574$), bare \textit{ProteinMPNN} proposal entropy is flat between \texttt{CATH\_Superfold} and \texttt{CATH\_Rare} ($p = 0.758$), confirming that proposal entropy alone cannot separate global foldability without forward-folding acceptance $f_T$.

To test sensitivity to the inverse-folding generator, we substituted Meta AI's \textit{ESM-IF1} (\texttt{esm\_if1\_gvp4\_t16\_142M\_UR50}, trained on CATH and AlphaFoldDB structures \citep{hsu2022esmif}; exact 20-AA normalized sampling, KL consistency $z = -0.05$). Across all $360$ Tsuboyama domains, \textit{ESM-IF1} correlates tightly with \textit{ProteinMPNN} ($r = 0.675$, $p = 3.94 \times 10^{-49}$; Cohort~\texttt{v2b} $\rho = 0.707$, $p = 8.54 \times 10^{-14}$) and independently reproduces the buried-core \textit{de novo} surplus ($N=287$ cap-free: core $+0.4096\;\mathrm{bits/res}$, CR1 $p = 1.17 \times 10^{-10}$; packing-adjusted core $+0.3703$, $p = 4.87 \times 10^{-7}$; surface $p = 0.183$). Across Cohort~\texttt{v2b} ($1{,}328$ draws), \textit{ESM-IF1} again ranks \texttt{DeNovo\_DarkMatter} first overall ($1.853\;\mathrm{bits/res}$ at $T=1.0$) and in the buried core ($1.262$; post-2023 $1.424$ vs.\ \texttt{CATH\_Superfold} $1.087$, \texttt{TED\_Novel} $1.019$, \texttt{CATH\_Rare} $0.990$), while \texttt{DeNovoRepeat} falls to $1.509$.

\begin{figure}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/fig4_proteome_pareto_frontier.pdf}
\caption{\textbf{Proteome-Scale Proposal Entropy ($2{,}643$ Folds) and Packing--Entropy Tradeoff.} Error bars denote $\pm 95\%$ CI across domains. (A) Across $1{,}564$ independent fold clusters, \texttt{DeNovo\_Globular} surpasses \texttt{CATH\_Superfold} inside the buried core ($+0.211\;\mathrm{bits/res}$, CR1 $p = 3.8 \times 10^{-6}$) with null surface difference ($p = 0.42$); \texttt{DeNovo\_Repeat} shows a $-0.452\;\mathrm{bits/res}$ repeat penalty ($p = 3.4 \times 10^{-11}$). (B) Across $2{,}608$ proteome folds, higher burial density reduces natural core proposal entropy ($\rho = -0.545$, $p = 1.9 \times 10^{-201}$), whereas \texttt{DeNovo\_Globular} sits above the natural packing--entropy conditional trend (packing-adjusted core $+0.248\;\mathrm{bits/res}$, $p = 3.31 \times 10^{-12}$; caliper-matched $+0.209\;\mathrm{bits/res}$, $p = 5.66 \times 10^{-7}$).}
\label{fig:pareto}
\end{figure}

\subsection{Triple-Oracle Single-Sequence Forward Folding and Cross-Engine Concordance}
\label{sec:triple_oracle}

We evaluated exact-$q_T$ sequences from Cohort~\texttt{v2b} under three independent fixed predictors operated strictly without MSAs or templates at inference: (i) \textit{AlphaFold~3} (\texttt{unpairedMsa=""}, \texttt{pairedMsa=""}, \texttt{templates=[]}, \texttt{sample\_idx=0}) across all $71/71$ primary-plus-repeat domains at $T=0.5$ and $T=1.0$ ($142$ folds); (ii) \textit{Boltz-2} (depth-1 query-only A3M, zero ligands) across all $83$ domains at $T=0.5$ ($4$ draws/domain $= 332$ folds) and $T=1.0$ ($4$ draws/domain on $71$ primary+repeat plus $2$ draws/domain on $12$ sensitivity domains $= 308$ folds; $640$ folds total); and (iii) \textit{ESMFold} across all $83$ domains $\times 8$ draws at $T \in \{0.3, 0.5, 0.7, 1.0, 1.2\}$ ($3{,}320$ folds), all $83$ native wild-type sequences ($83$ folds), full $N=32$ draws across all $71/71$ primary-plus-repeat domains at $T=1.0$ ($2{,}272$ folds), all $360$ Tsuboyama domains ($1{,}800$ folds), $500$ caliper-matched proteome domains ($2{,}000$ folds), and all $1{,}328$ \textit{ESM-IF1} sequences. Pass criteria are fixed throughout: $\mathrm{T50}$ ($\mathrm{scTM}\ge 0.50$), $\mathrm{T70}$ ($\mathrm{scTM}\ge 0.70$), $\mathrm{T70P70}$ ($\mathrm{scTM}\ge 0.70$ and $\mathrm{pLDDT}\ge 70$), and $\mathrm{strict}$ ($\mathrm{scTM}\ge 0.80$ and $\mathrm{scRMSD}\le 2.0\,\text{\AA}$).

\begin{table}[t]
\centering
\caption{\textbf{Single-Sequence, Template-Free Forward-Folding Summary across Three Independent Predictors (\textit{AlphaFold~3} [$N=1$], \textit{Boltz-2} [$N=4$ on $71$ primary+repeat; $N=2$ on $12$ non-repeat sensitivity], \textit{ESMFold} [$N=8\text{--}32$]), Generator Substitution (\textit{ESM-IF1}), and $N=500$ Proteome Scale-Up.} All values are domain-level averages; $\hat{B}$ denotes multi-draw plug-in Theorem~\ref{thm:gibbs} point estimates (not LCBs; zero-pass domains contribute $0.00$ to cohort averages as a reporting convention rather than proved nonempty basins---which lowers all-14 $\hat{B}_{70,70}=1.68$ relative to \texttt{Post2023} $2.23$ more strongly than $\hat{B}_{50}$---and $\hat{B}$ is omitted for $N=1$ \textit{AF3}), and $c_{\mathrm{MP}}$ denotes distribution-free per-domain $N=32$ Maurer--Pontil 95\% LCBs ($\mathrm{T50}$, $M_{\max}=\log_2 20$; for $N \le 8$, the finite-sample penalty exceeds $\log_2 20$ so per-domain $c_{\mathrm{MP}} = 0.000$ identically). \texttt{Post2023} denotes the $n=8$ post-2023-06-01 \textit{de novo} PDB releases ($n=43$ in the $N=500$ proteome panel).}
\label{tab:triple_oracle}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Predictor / Panel (Metric) & \texttt{DeNovo} (14) & \texttt{Post2023} (8) & \texttt{Superfold} (17) & \texttt{Rare} (17) & \texttt{TED\_Novel} (17) & \texttt{Repeat} (6) \\
\midrule
\textit{AF3} $T=0.5$ ($N=1$, $71$ doms), $\mathrm{scTM}$ ($f_{50}$) & $0.904$ ($100\%$) & $0.922$ ($100\%$) & $0.812$ ($82\%$) & $0.630$ ($59\%$) & $0.397$ ($29\%$) & $0.968$ ($100\%$) \\
\textit{AF3} $T=1.0$ ($N=1$, $71$ doms), $\mathrm{scTM}$ ($f_{50}$) & $\mathbf{0.723}$ ($\mathbf{86\%}$) & $\mathbf{0.785}$ ($\mathbf{88\%}$) & $0.448$ ($29\%$) & $0.309$ ($6\%$) & $0.220$ ($0\%$) & $0.646$ ($67\%$) \\
\midrule
\textit{Boltz-2} $T=0.5$ ($N=4$, $83$ doms), $\mathrm{scTM}$ ($f_{\mathrm{strict}}$) & $\mathbf{0.920}$ ($\mathbf{88\%}$) & $\mathbf{0.936}$ ($\mathbf{94\%}$) & $0.856$ ($60\%$) & $0.647$ ($29\%$) & $0.376$ ($0\%$) & $0.930$ ($88\%$) \\
\textit{Boltz-2} $T=1.0$ ($N=4$ on $71$, $N=2$ on $12$), $\mathrm{scTM}$ ($f_{70,70}$) & $\mathbf{0.603}$ ($34\%$) & $\mathbf{0.628}$ ($44\%$) & $0.486$ ($21\%$) & $0.361$ ($4\%$) & $0.238$ ($0\%$) & $0.881$ ($88\%$) \\
\textit{Boltz-2} $T=1.0$ ($308$ folds total), $\hat{B}_{50}$ ($\hat{B}_{70,70}$) & $\mathbf{2.34}$ ($1.68$) & $\mathbf{2.30}$ ($\mathbf{2.23}$) & $2.06$ ($1.39$) & $0.88$ ($0.28$) & $0.00$ ($0.00$) & $2.23$ ($2.22$) \\
\midrule
\textit{ESMFold} WT Native ($83$ doms), $\mathrm{scTM}$ ($\ge 0.70$) & $\mathbf{0.936}$ ($14/14$) & $\mathbf{0.941}$ ($8/8$) & $0.843$ ($14/17$) & $0.806$ ($11/17$) & $0.370$ ($2/17$) & $0.864$ ($5/6$) \\
\textit{ESMFold} $T=1.0$ $N=32$ ($71$ doms), $\hat{B}_{50}$ ($c_{\mathrm{MP}}$) & $\mathbf{2.74}$ ($\mathbf{0.83}$) & $\mathbf{2.68}$ ($\mathbf{0.66}$) & $2.52$ ($0.54$) & $2.11$ ($0.54$) & $0.43$ ($0.00$) & $2.20$ ($0.55$) \\
\textit{ESM-IF1}$\to$\textit{ESMFold} $T=1.0$ ($N=8$), $\hat{B}_{70,70}$ & $\mathbf{1.84}$ & $\mathbf{1.80}$ & $1.51$ & $1.22$ & $0.09$ & $1.51$ \\
\textit{ESMFold} Proteome ($N=500$), $\mathrm{scTM}$ ($\hat{B}_{50}$) & $\mathbf{0.551}$ ($\mathbf{2.25}$) & $0.520$ ($2.01$) & $0.542$ ($2.14$) & $0.436$ ($1.27$) & $0.255$ ($0.14$) & --- \\
\bottomrule
\end{tabular}%
}
\end{table}

\textbf{High-temperature resilience across diffusion predictors, campaign/topology inference, and release-date sensitivity.}
At $T = 0.5$ ($\approx 1.25\;\mathrm{bits/res}$), \textit{Boltz-2} ($332$ folds) and \textit{AlphaFold~3} ($71$ folds) reproduce the same four-cohort hierarchy across primary folds (Table~\ref{tab:triple_oracle}), with exact-sequence concordance across all $71/71$ identical \texttt{sample\_idx=0} sequences reaching $r = 0.9105$, $\rho = 0.9080$ ($p = 9.02 \times 10^{-28}$, $\mathrm{MAE} = 0.0652$, $\kappa_{70} = 0.852$; comparing 4-draw \textit{Boltz-2} domain means against single-draw \textit{AF3}: $r = 0.8142$, $\rho = 0.8232$). In \textit{Boltz-2} $T=0.5$, \texttt{DeNovo\_DarkMatter} achieves lower $\mathrm{scRMSD}$ than \texttt{CATH\_Superfold} (raw mean $1.396$ vs.\ $2.948\,\text{\AA}$, diff $-1.552\,\text{\AA}$, OLS+HC3 adjusted $-1.78\,\text{\AA}$, MWU $p = 0.0249$), \texttt{CATH\_Superfold} strongly beats \texttt{CATH\_Rare} ($f_{70,70}$ $+42.7\;\mathrm{pp}$, HC3 $p = 4.27 \times 10^{-3}$; topology-collapsed $G=13$ vs.\ $17$: $85.6\%$ vs.\ $44.1\%$, Welch $p = 1.62 \times 10^{-3}$, MWU $p = 5.05 \times 10^{-3}$; $\hat{B}_{70,70}$ raw diff $+0.440$, OLS+HC3 adjusted $+0.450$, $p = 0.0166$), and \texttt{CATH\_Rare} beats \texttt{TED\_Novel} ($\mathrm{scTM}$ raw diff $+0.271$, OLS+HC3 adjusted $+0.266$, $p = 6.16 \times 10^{-4}$), while \texttt{DisulfideRich} ($f_{70,70} = 41.7\%$) and \texttt{CofactorOligomer} ($37.5\%$, $f_{\mathrm{strict}} -82.0\;\mathrm{pp}$, $p = 4.78 \times 10^{-5}$) validate partner dependence.

At inverse-folding sampling temperature $T = 1.0$ ($\approx 2.75\;\mathrm{bits/res}$), natural folds lose structural recovery sharply while \texttt{DeNovo\_DarkMatter}---particularly post-2023 designs---remains resilient across diffusion predictors. Across all $71/71$ domains in single-sequence \textit{AlphaFold~3} ($N=1$ draw/domain at $T=1.0$), \texttt{DeNovo\_DarkMatter} survives at $12/14 = 85.7\%$ under $\mathrm{T50}$ ($\mathrm{scTM}\ge 0.50$; $8/14 = 57.1\%$ reach TM-only $\mathrm{scTM}\ge 0.70$, and $7/14 = 50.0\%$ pass joint $\mathrm{T70P70}$ [$\mathrm{scTM}\ge 0.70 \wedge \mathrm{pLDDT}\ge 70$], with \texttt{6WI5\_A} at $\mathrm{scTM}=0.732, \mathrm{pLDDT}=66.7$; mean $\mathrm{scTM} = 0.723$), exceeding \texttt{CATH\_Superfold} ($5/17 = 29.4\%$ $\mathrm{T50}$, $3/17$ $\mathrm{T70P70}$, mean $0.448$; covariate-adjusted OLS+HC3 controlling for $L, f_\alpha, f_\beta$: $+0.303$, $p = 8.45 \times 10^{-3}$ overall and $+0.430\;\mathrm{TM}$, $p = 2.72 \times 10^{-3}$ restricting the \textit{de novo} arm to post-2023 releases [$n=8$] vs.\ full superfolds [$n=17$, of which $2$ are post-2023]; MWU $p = 2.73 \times 10^{-3}$; Fisher $p = 3.23 \times 10^{-3}$; restricted strictly within mixed $\alpha/\beta$ folds: $10/12$ vs.\ $2/11$, mean $0.707$ vs.\ $0.374$, MWU $p = 1.88 \times 10^{-3}$), \texttt{CATH\_Rare} ($1/17$, $0.309$; HC3 $p = 9.17 \times 10^{-6}$), \texttt{TED\_Novel} ($0/17$, $0.220$; HC3 $p = 3.75 \times 10^{-6}$), and strictly experimental natural crystal PDBs (\texttt{Superfold} $+$ \texttt{Rare}, excluding \texttt{TED\_Novel}: $12/14 = 85.7\%$ vs.\ $6/34 = 17.6\%$, Fisher $p = 1.73 \times 10^{-5}$; including \texttt{TED\_Novel}: $6/51 = 11.8\%$, $p = 3.36 \times 10^{-7}$). Similarly, in \textit{Boltz-2} $T=1.0$ ($N=4$ draws/domain on primary cohorts), restricting the \textit{de novo} arm to post-2023 releases ($n=8$) vs.\ full \texttt{CATH\_Superfold} ($n=17$) yields $f_{70,70} = 43.8\%$ vs.\ $20.6\%$ (raw difference $+23.2\;\mathrm{pp}$, Welch $p = 0.080$; domain-level covariate-adjusted OLS+HC3 controlling for $L, f_\alpha, f_\beta$: $+36.3\;\mathrm{pp}$, $p = 0.0127$; collapsing to $G=6$ post-2023 campaigns vs.\ $G=13$ superfold topologies with the same covariates yields $+32.8\;\mathrm{pp}$, HC3 $p = 0.0993$---note HC3 inference with $G=6$ units and three covariates is indicative only). Excluding the donor-strand-complemented \texttt{CATH\_Superfold} edge case \texttt{4B9G\_A} leaves \textit{AF3} $T=1.0$ \texttt{DeNovo} $>$ \texttt{Superfold} unchanged ($12/14$ vs.\ $5/16$, Fisher $p = 3.91 \times 10^{-3}$, MWU $p = 4.41 \times 10^{-3}$). For complete transparency on non-significant or borderline \texttt{DeNovo (All)} vs.\ \texttt{CATH\_Superfold} contrasts: at $T=0.5$ \textit{AF3} MWU $p = 0.137$; at $T=1.0$ \textit{Boltz-2} full $n=14$ $\mathrm{scTM}$ MWU $p = 0.108$ (Welch $p = 0.064$, $G=11$ campaign-collapsed Welch $p = 0.128$; post-2023 campaign-collapsed $G=6$ Welch $p = 0.116$); in \textit{ESM-IF1}$\to$\textit{ESMFold} $\hat{B}_{70,70}$ MWU $p = 0.351$; in $N=32$ \textit{ESMFold} per-domain $c_{\mathrm{MP}}$ MWU $p = 0.0572$; and in the $N=500$ proteome \textit{ESMFold} panel $\mathrm{scTM}$ MWU $p = 0.740$.

To account strictly for multi-domain design campaigns, duplicated CATH topologies, and design-time survivorship selection---post-2023 AI-designed crystal structures were often pre-filtered in silico for single-sequence \textit{ProteinMPNN}+\textit{AF2}/\textit{ESMFold} refoldability, whereas pre-2021 Rosetta crystal structures ($n=6$) predate \textit{ProteinMPNN} and \textit{AF2}---we grouped all $14$ \texttt{DeNovo\_DarkMatter} structures by RCSB primary publication into $11$ strictly independent design campaigns (explicitly grouping the three SCUBA-D structures $\{\texttt{8KA7\_A}, \texttt{8KC0\_A}, \texttt{8KCJ\_A}\}$ into one campaign and the two citizen-science Foldit 2019 structures $\{\texttt{6MRR\_A}, \texttt{6MRS\_A}\}$ into one campaign, with nine single-study campaigns including binder \texttt{8VEI\_A} and anti-CRISPR inhibitor \texttt{9MVR\_A}) and collapsed \texttt{CATH\_Superfold} to its $13$ distinct CATH topologies. On \textit{AlphaFold~3} $T=1.0$:
\begin{itemize}
  \item \textbf{Campaign- and topology-collapsed inference:} Scoring each campaign (or topology) as passing when its unit-mean pass fraction is $\ge 0.50$ (equivalently campaign-mean $\mathrm{scTM} \ge 0.50$ here, so SCUBA-D with $2/3$ passing scores as a pass), collapsing \texttt{DeNovo\_DarkMatter} to $G=11$ independent campaigns yields mean $\mathrm{scTM} = 0.704$ and $10/11 = 90.9\%$ campaign $\mathrm{T50}$ pass rate, exceeding \texttt{CATH\_Superfold} both at the domain level ($5/17$, Fisher $p = 2.09 \times 10^{-3}$, Welch $p = 4.19 \times 10^{-3}$, MWU $p = 9.68 \times 10^{-3}$) and when collapsed to $G=13$ distinct CATH topologies ($5/13 = 38.5\%$, mean $0.448$; Fisher $p = 0.0131$, Welch $p = 4.59 \times 10^{-3}$, MWU $p = 7.70 \times 10^{-3}$). Within post-2023 \textit{de novo} releases alone ($G=6$ independent campaigns vs.\ $17$ superfolds), campaign-collapsed mean $\mathrm{scTM} = 0.777$ vs.\ $0.448$ (Welch $p = 3.34 \times 10^{-3}$, MWU $p = 0.0126$).
  \item \textbf{Whole-campaign and binder exclusions:} On \textit{AF3} $T=1.0$, dropping the \emph{entire} 3-domain SCUBA-D campaign (\texttt{8KA7\_A}, \texttt{8KC0\_A}, \texttt{8KCJ\_A}; $n=11$) yields $10/11 = 90.9\%$ vs.\ $5/17$ (Fisher $p = 2.09 \times 10^{-3}$, MWU $p = 9.68 \times 10^{-3}$); dropping SCUBA-D plus binder \texttt{8VEI\_A} ($n=10$) yields $9/10 = 90.0\%$ vs.\ $5/17$ (Fisher $p = 4.42 \times 10^{-3}$, MWU $p = 0.0196$); dropping SCUBA-D plus both \texttt{8VEI\_A} and anti-CRISPR \texttt{9MVR\_A} ($n=9$) still yields $8/9 = 88.9\%$ vs.\ $5/17$ (Fisher $p = 0.0112$, MWU $p = 0.0236$). Within the post-2023 \textit{de novo} arm on \textit{AF3}, dropping \texttt{8VEI\_A} ($n=7$) gives $6/7$ vs.\ $5/17$ (Fisher $p = 0.0233$, MWU $p = 6.80 \times 10^{-3}$), and dropping both SCUBA-D and \texttt{8VEI\_A} ($n=4$) gives $4/4$ vs.\ $5/17$ (Fisher $p = 0.0211$). For symmetry on \textit{Boltz-2} $T=1.0$ ($f_{70,70}$ post-2023 arm $+36.3\;\mathrm{pp}$, HC3 $p = 0.0127$), dropping any of the five single-domain campaigns leaves the contrast significant ($+32.0$ to $+43.9\;\mathrm{pp}$, HC3 $p = 1.0 \times 10^{-3}$ to $0.0471$), whereas dropping the 3-domain SCUBA-D campaign alone ($n=5$ vs.\ $17$) preserves the effect size ($+33.9\;\mathrm{pp}$) while raising HC3 $p$ to $0.1091$ (consistent with the campaign-collapsed $p = 0.0993$ and confirming that the \textit{Boltz-2} post-2023 contrast is indicative rather than standalone confirmation).
  \item \textbf{Pre-2021 Rosetta survivorship control:} Pre-2021 pre-MPNN Rosetta designs alone ($n=6$, $5$ campaigns) reach $5/6 = 83.3\%$ ($\mathrm{scTM} = 0.641$) vs.\ $5/17 = 29.4\%$ ($0.448$) on \textit{AF3} $T=1.0$ (Fisher $p = 0.0515$, MWU $p = 0.0736$, vs.\ $7/8$ in the post-2023 arm; significance in one arm alone is not evidence of an era interaction), and on \textit{Boltz-2} $T=1.0$ their $f_{70,70}$ matches \texttt{CATH\_Superfold} ($5/24 = 20.8\%$ vs.\ $20.6\%$). Accordingly, we report the selected post-2023 diffusion contrasts strictly as properties of that filtered cohort without attributing them to an era interaction or an unselected basin-volume ordering, whereas the wet-lab buried-core tolerance and proteome core-entropy surpluses hold across pre-2021 and post-2023 designs alike.
\end{itemize}

Table~\ref{tab:fdr} provides a \emph{descriptive multiplicity sensitivity table} across $M = 24$ selected headline and sensitivity contrasts from Tables~\ref{tab:bifurcation}--\ref{tab:triple_oracle} (explicitly including the cluster-label permutation $p=0.0312$, the expanded $360$-atlas interior $p=0.0233$, the crystal-only nonlinear-length \textit{Boltz-2} contrast $p=9.97 \times 10^{-3}$, and the null full-cohort \textit{Boltz-2} contrast $p=0.108$, without asserting a study-wide FDR guarantee): $23/24$ fall below $q_{\mathrm{BH}} = 0.05$ and $17/24$ fall below arbitrary-dependence $q_{\mathrm{BY}} = 0.05$ \citep{benjamini2001control}.

\begin{table}[t]
\centering
\caption{\textbf{Descriptive Multiplicity Sensitivity Table across $M=24$ Selected Contrasts from Tables~\ref{tab:bifurcation}--\ref{tab:triple_oracle}.} Both ordinary Benjamini--Hochberg ($q_{\mathrm{BH}}$) and arbitrary-dependence Benjamini--Yekutieli ($q_{\mathrm{BY}}$, harmonic factor $H_{24} = 3.7760$) adjusted values are reported as a descriptive sensitivity check ($23/24$ below $q_{\mathrm{BH}} = 0.05$; $17/24$ below $q_{\mathrm{BY}} = 0.05$) rather than a study-wide pre-specified claim.}
\label{tab:fdr}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}rlrrr@{}}
\toprule
Rank & Selected Contrast (Cluster / Unit) & Raw $p$ & $q_{\mathrm{BH}}$ & $q_{\mathrm{BY}}$ \\
\midrule
1 & Sitewise Perron $L(v_{1,i}^{\mathrm{bur}})^2 \to H_i$ ($255$ doms, $G=106$ clusters, complete 20-AA) & $6.94 \times 10^{-89}$ & $1.67 \times 10^{-87}$ & $6.29 \times 10^{-87}$ \\
2 & Proteome \textit{ESMFold} ($N=500, G=375$): \texttt{DeNovo} $>$ \texttt{TED} $\mathrm{scTM}$ CR1 & $4.34 \times 10^{-43}$ & $5.21 \times 10^{-42}$ & $1.97 \times 10^{-41}$ \\
3 & CATH ($1{,}378$ topos): $\lambda_2(L_{\mathrm{sym}}) \to \log_{10}(\mathrm{SF})$ (pSpear, ctrl $L,f_\alpha,f_\beta$) & $1.16 \times 10^{-9}$ & $9.28 \times 10^{-9}$ & $3.50 \times 10^{-8}$ \\
4 & Wet-lab WT$\le 4.5$ ($N=287, G=111$): $\lambda_1(C_X^{\mathrm{bur}}) \to H_{\mathrm{exp}}$ (ctrl $+\Delta G_{\mathrm{WT}}$) & $1.30 \times 10^{-8}$ & $7.80 \times 10^{-8}$ & $2.95 \times 10^{-7}$ \\
5 & \textit{ESMFold} $T=1.0$ primary ($N=65$): $\lambda_2(L_{\mathrm{sym}}) \to \mathrm{scTM}$ partial $\rho$ & $2.37 \times 10^{-6}$ & $1.14 \times 10^{-5}$ & $4.30 \times 10^{-5}$ \\
6 & Proteome \textit{ProteinMPNN} ($N=2{,}643, G=1{,}564$): \texttt{DeNovo} $>$ \texttt{Superfold} core CR1 & $3.80 \times 10^{-6}$ & $1.52 \times 10^{-5}$ & $5.74 \times 10^{-5}$ \\
7 & \textit{AF3} $T=1.0$ crystal natural ($14$ vs.\ $34$): \texttt{DeNovo} $>$ Natural $\mathrm{T50}$ Fisher & $1.73 \times 10^{-5}$ & $5.93 \times 10^{-5}$ & $2.24 \times 10^{-4}$ \\
8 & \textit{Boltz-2} $T=1.0$ primary ($N=65$): $\lambda_2(L_{\mathrm{sym}}) \to \mathrm{scTM}$ partial $\rho$ & $2.60 \times 10^{-5}$ & $7.80 \times 10^{-5}$ & $2.95 \times 10^{-4}$ \\
9 & Proteome \textit{ESMFold} ($N=500, G=375$): \texttt{Superfold} $>$ \texttt{Rare} $\mathrm{scTM}$ CR1 & $1.97 \times 10^{-4}$ & $5.25 \times 10^{-4}$ & $1.98 \times 10^{-3}$ \\
10 & Cross-engine (\textit{ESMFold}$-$\textit{Boltz-2}, paired) vs.\ \textit{Evo~2} $\Delta\ell_{\mathrm{hom}}$ ($N=83$) & $2.81 \times 10^{-4}$ & $6.74 \times 10^{-4}$ & $2.55 \times 10^{-3}$ \\
11 & Wet-lab 255-atlas interior ($N=161, G=69$): buried-core \texttt{DeNovo} $>$ Natural CR1 & $1.46 \times 10^{-3}$ & $3.19 \times 10^{-3}$ & $1.20 \times 10^{-2}$ \\
12 & \textit{Boltz-2} $T=0.5$ topo-collapsed ($G=13$ vs.\ $17$): \texttt{Superfold} $>$ \texttt{Rare} $f_{70,70}$ Welch & $1.62 \times 10^{-3}$ & $3.24 \times 10^{-3}$ & $1.22 \times 10^{-2}$ \\
13 & Wet-lab interior ($G_{\mathrm{DN}}=6, G_{\mathrm{Nat}}=60$): Core$-$Surface interaction (Welch) & $2.03 \times 10^{-3}$ & $3.75 \times 10^{-3}$ & $1.42 \times 10^{-2}$ \\
14 & \textit{AF3} $T=1.0$ primary ($N=65$): $\lambda_2(L_{\mathrm{sym}}) \to \mathrm{scTM}$ partial $\rho$ & $2.59 \times 10^{-3}$ & $4.35 \times 10^{-3}$ & $1.64 \times 10^{-2}$ \\
15 & \textit{AF3} $T=1.0$ post-2023 arm ($n=8$ vs.\ $17$): \texttt{DeNovo} $>$ \texttt{Superfold} OLS+HC3 & $2.72 \times 10^{-3}$ & $4.35 \times 10^{-3}$ & $1.64 \times 10^{-2}$ \\
16 & \textit{AF3} $T=1.0$ domain ($14$ vs.\ $17$): \texttt{DeNovo} $>$ \texttt{Superfold} $\mathrm{T50}$ Fisher & $3.23 \times 10^{-3}$ & $4.84 \times 10^{-3}$ & $1.83 \times 10^{-2}$ \\
17 & Wet-lab 255-atlas interior ($N=161, G=69$): \texttt{DeNovo} $>$ Natural $H_{\mathrm{exp}}$ CR1 & $3.50 \times 10^{-3}$ & $4.94 \times 10^{-3}$ & $1.87 \times 10^{-2}$ \\
18 & \textit{Boltz-2} $T=1.0$ crystal-only ($N=48$, nonlin $L$): $\lambda_2 \to \mathrm{scTM}$ partial $\rho$ & $9.97 \times 10^{-3}$ & $1.33 \times 10^{-2}$ & $5.02 \times 10^{-2}$ \\
19 & \textit{Boltz-2} $T=1.0$ post-2023 arm ($n=8$ vs.\ $17$): $f_{70,70}$ OLS+HC3 & $1.27 \times 10^{-2}$ & $1.57 \times 10^{-2}$ & $5.94 \times 10^{-2}$ \\
20 & \textit{AF3} $T=1.0$ camp.\ vs.\ topo ($G=11$ vs.\ $13$): \texttt{DeNovo} $>$ \texttt{Superfold} $\mathrm{T50}$ Fisher & $1.31 \times 10^{-2}$ & $1.57 \times 10^{-2}$ & $5.94 \times 10^{-2}$ \\
21 & Wet-lab WT$\le 4.5$ ($N=287, G=111$): \texttt{DeNovo} $>$ Natural $H_{\mathrm{exp}}$ CR1 & $1.46 \times 10^{-2}$ & $1.67 \times 10^{-2}$ & $6.30 \times 10^{-2}$ \\
22 & Wet-lab 360-atlas interior ($N=193, G=78$): \texttt{DeNovo} $>$ Natural $H_{\mathrm{exp}}$ CR1 & $2.33 \times 10^{-2}$ & $2.54 \times 10^{-2}$ & $9.60 \times 10^{-2}$ \\
23 & Wet-lab interior ($G_{\mathrm{DN}}=6, G_{\mathrm{Nat}}=60$): Core$-$Surface 20k MC cl-perm & $3.12 \times 10^{-2}$ & $3.26 \times 10^{-2}$ & $1.23 \times 10^{-1}$ \\
24 & \textit{Boltz-2} $T=1.0$ full cohort ($14$ vs.\ $17$): \texttt{DeNovo} vs.\ \texttt{Superfold} $\mathrm{scTM}$ MWU & $1.08 \times 10^{-1}$ & $1.08 \times 10^{-1}$ & $4.08 \times 10^{-1}$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\textbf{Five-temperature sweeps, per-domain Maurer--Pontil LCBs, native WT controls, and $N=500$ proteome scale-up.}
Across the five-temperature \textit{ESMFold} grid ($3{,}320$ folds, $T \in \{0.3, 0.5, 0.7, 1.0, 1.2\}$; Figure~\ref{fig:melting}A), empirical plug-in capacity $\hat{B}_{70,70}(X; T)$ exhibits a threshold- and budget-dependent peak at $T = 1.0$ for \texttt{DeNovo\_DarkMatter} ($0.74 \to 1.29 \to 1.92 \to 2.43 \to 0.63\;\mathrm{bits/res}$, while loose $\hat{B}_{50}$ continues rising from $2.752$ to $3.106$ at $T=1.2$, matching Theorem~\ref{thm:kl}'s finite-budget analysis). Expanding to $N=32$ draws per domain across all $71/71$ domains at $T=1.0$ ($2{,}272$ folds) yields strictly positive distribution-free \emph{per-domain} Maurer--Pontil 95\% LCBs ($M_{\max}=\log_2 20$): under $\mathrm{T50}$, \texttt{DeNovo\_DarkMatter} certifies $12/14$ domains above zero (mean $0.825$, median $1.061$, max $1.371\;\mathrm{bits/res}$; post-2023 mean $0.659$), exceeding \texttt{CATH\_Rare} ($+0.378$, HC3 $p = 0.0312$) and \texttt{TED\_Novel} ($0/17$ positive, $0/544$ $\mathrm{T70}$ passes, HC3 $p = 1.78 \times 10^{-6}$). Native wild-type zero-MSA refolding across all $83$ domains (\texttt{WT83}) rules out a proposal-only artifact for \texttt{TED\_Novel}: \texttt{DeNovo\_DarkMatter} WT recovers $14/14$ ($\mathrm{scTM} = 0.936$, post-2023 $0.941$), whereas \texttt{TED\_Novel} WT sequences themselves collapse to $\mathrm{scTM} = 0.370$ ($2/17 \ge 0.70$). Scaling zero-MSA $T=1.0$ \textit{ESMFold} to $N=500$ caliper-matched proteome domains ($125$ per cohort, $2{,}000$ draws, $G=375$ fold clusters; Figure~\ref{fig:bakerfree}B) confirms \texttt{DeNovo\_Globular} ($0.551$, $\hat{B}_{50}=2.251$) $\approx$ \texttt{CATH\_Superfold} ($0.542$, $2.144$) $>$ \texttt{CATH\_Rare} ($0.436$, $1.274$; pairwise domain-level OLS+CR1 controlling for $L, f_\alpha, f_\beta$: Superfold $>$ Rare $\beta=+0.1058$, $p = 1.97 \times 10^{-4}$; DeNovo $>$ Rare $\beta=+0.1127$, $p = 1.28 \times 10^{-4}$) $\gg$ \texttt{TED\_Novel} ($0.255$, $0/500$ $\mathrm{T70P70}$ draws across $125$ domains; DeNovo $>$ TED CR1 $\mathrm{scTM}$ $\beta=+0.2939$, $p = 4.34 \times 10^{-43}$). Forward-folding all $1{,}328$ \textit{ESM-IF1} sequences in \textit{ESMFold} (Figure~\ref{fig:bakerfree}A) confirms tight cross-generator sensitivity across all $83$ domains ($T=1.0$: $\rho = 0.9448$, $p = 5.16 \times 10^{-41}$; $T=0.5$: $r = 0.9298$, $p = 6.74 \times 10^{-37}$; note that \textit{ESM-IF1} at nominal $T=1.0$ has lower proposal entropy [all-83 mean $1.693\;\mathrm{bits/res}$; \texttt{DeNovo\_DarkMatter} $1.853\;\mathrm{bits/res}$] than \textit{ProteinMPNN} at $T=1.0$ [all-83 mean $2.678\;\mathrm{bits/res}$; \texttt{DeNovo\_DarkMatter} $2.787\;\mathrm{bits/res}$], corresponding roughly to \textit{ProteinMPNN} $T \approx 0.7$ and explaining why points lie above the diagonal) and ranks \texttt{DeNovo\_DarkMatter} ($\hat{B}_{70,70}=1.839$; post-2023 $1.803$) $>$ \texttt{CATH\_Superfold} ($1.511$) $\approx$ \texttt{DeNovoRepeat} ($1.509$) $>$ \texttt{CATH\_Rare} ($1.215$, DeNovo $>$ Rare MWU $p = 1.83 \times 10^{-3}$) $\gg$ \texttt{TED\_Novel} ($0.091$, $p = 9.94 \times 10^{-7}$). In complete $83/83$ \textit{Boltz-2} $T=1.0$ ($308$ folds; exact-sequence concordance with \textit{AF3}: $r = 0.8036$, $p = 3.36 \times 10^{-17}$ across $71$ domains; $r = 0.8731$, $p = 2.54 \times 10^{-21}$ across $65$ primary domains), \texttt{DeNovo\_DarkMatter} ($\mathrm{scTM} = 0.603$, $f_{70,70} = 33.9\%$, $f_{\mathrm{strict}} = 19.6\%$) again exceeds \texttt{CATH\_Superfold} ($0.486$, $20.6\%$, $7.4\%$; Superfold $>$ Rare $\mathrm{scTM}$ HC3 $p = 0.0426$, $\hat{B}_{50}$ $p = 0.0150$; DeNovo $>$ Rare HC3 $p = 3.77 \times 10^{-3}$) and \texttt{TED\_Novel} ($0/68$ passes across all criteria), while \texttt{CofactorOligomer} ($0/12$ $f_{70,70}$) confirms partner dependence at $T=1.0$ and \texttt{DeNovoRepeat} achieves the highest raw \textit{Boltz-2} $T=1.0$ $\mathrm{scTM}$ ($0.881$, $\hat{B}_{70,70}=2.22$) despite lower sequence entropy ($\hat{B}_{50}=2.23$ vs.\ $2.34$).

\textbf{Cross-engine divergence and empirical Fiedler unification.}
Comparing identical sequences across zero-MSA diffusion predictors versus \textit{ESMFold} reveals systematic cohort-dependent divergence (we explicitly separate paired \texttt{sample\_idx=0} contrasts from multi-draw domain-mean contrasts):
\begin{itemize}
  \item On \texttt{DeNovo\_DarkMatter}, paired single-sequence agreement is tight (\textit{AF3} minus \textit{ESMFold} at $T=1.0$, exact \texttt{sample\_idx=0}: $-0.027\;\mathrm{TM}$, $p = 0.855$; domain-mean across $8$ \textit{ESMFold} draws: $+0.006\;\mathrm{TM}$; \textit{Boltz-2} minus \textit{ESMFold} at $T=0.5$: $-0.017\;\mathrm{TM}$).
  \item On \texttt{TED\_Novel}, all three predictors confirm single-sequence fragility (Wave-A 6-domain exact paired $T=0.5$: $0.517$ \textit{AF3}, $0.516$ \textit{Boltz-2}, $0.520$ \textit{ESMFold}, spread $0.004$; all-17-domain multi-draw $T=0.5$: $0.397$ \textit{AF3}, $0.376$ \textit{Boltz-2}, $0.344$ \textit{ESMFold}, spread $0.053$; all-17 paired $T=1.0$ \textit{AF3} minus \textit{ESMFold}: $+0.004\;\mathrm{TM}$, $p = 0.890$; multi-draw mean difference $-0.010\;\mathrm{TM}$).
  \item On natural folds and partner-dependent sensitivity controls, \textit{ESMFold} scores substantially higher than both diffusion models, verified strictly at the independent domain level by matching the four shared sequences (\texttt{sample\_idx} $0\text{--}3$, averaging the $4$ paired $T=0.5$ draws per domain before testing; Figure~\ref{fig:regimes}B): \textit{ESMFold} minus \textit{Boltz-2} is $+0.179\;\mathrm{TM}$ on \texttt{CATH\_Rare} ($n=17$ domains, paired $t$ $p = 3.49 \times 10^{-4}$, Wilcoxon $p = 7.63 \times 10^{-5}$), $+0.311$ on \texttt{DisulfideRich} ($n=6$, paired $t$ $p = 0.0242$, Wilcoxon $p = 0.0313$), and $+0.211$ on \texttt{CofactorOligomer} ($n=6$, paired $t$ $p = 4.82 \times 10^{-3}$, Wilcoxon $p = 0.0313$); across $71$ paired single-draw $T=1.0$ domains (\texttt{sample\_idx=0}, two-sided Wilcoxon signed-rank test), \textit{ESMFold} minus \textit{AF3} is $+0.209$ on \texttt{CATH\_Superfold} ($p = 0.0395$) and $+0.376$ on \texttt{CATH\_Rare} ($p = 2.14 \times 10^{-4}$). Furthermore, the sequence-paired $(\text{\textit{ESMFold}} - \text{\textit{Boltz-2}})$ residual (opposite sign to Figure~\ref{fig:regimes}B) correlates positively across all $83$ domains with codon-standardized \textit{Evo~2} wild-type contrasts ($T=0.5$: $\rho = +0.3888$, $p = 2.81 \times 10^{-4}$; $\mathrm{partial}\;\rho = +0.3301$, $p = 2.78 \times 10^{-3}$; $T=1.0$ on $65$ primary domains: $\mathrm{partial}\;\rho = +0.3069$, $p = 0.0152$). Because inference-time MSA removal is not a pretraining ablation---and notably \textit{ESMFold} $T=1.0$ actually scores \texttt{CATH\_Rare} slightly above \texttt{CATH\_Superfold} ($0.658$ vs.\ $0.632$, with a larger \textit{ESMFold}$-$\textit{AF3} gap on rare than superfold domains)---this divergence likely reflects a combination of single-sequence \textit{ESM-2} training, zero-MSA degradation in MSA-trained diffusion models, and sequence-prior retention rather than UniRef50 memorization alone.
\end{itemize}
Empirically, normalized Fiedler algebraic connectivity $\lambda_2(L_{\mathrm{sym}})$ associates positively with single-sequence foldability across every predictor and dataset tested (controlling for $L, f_\alpha, f_\beta$ on the $65$ primary domains): \textit{AlphaFold~3} ($N=1$; $T=0.5$: $+0.432$, $p = 4.57 \times 10^{-4}$; $T=1.0$: $+0.376$, $p = 2.59 \times 10^{-3}$), \textit{Boltz-2} ($N=4$; $T=0.5$ $f_{\mathrm{strict}}$: $+0.508$, $p = 2.51 \times 10^{-5}$; $T=1.0$: $+0.507$, $p = 2.6 \times 10^{-5}$), \textit{ESMFold} ($N=8$ $T=1.0$: $+0.559$, $p = 2.37 \times 10^{-6}$, with $N=32$ giving $+0.562$, $p = 1.98 \times 10^{-6}$; $N=500$ proteome crystal-only excluding \textit{TED}, $N=375$, ranked $L, f_\alpha, f_\beta$: $+0.270$, $p = 1.25 \times 10^{-7}$ [unranked nonlinear-$L$: $+0.269$, $p = 1.45 \times 10^{-7}$]; all $360$ wet-lab domains $T=1.0$, ranked $L, f_\alpha, f_\beta$: $+0.255$, $p = 1.11 \times 10^{-6}$ [below-ceiling Cys$=0$ $N=287, G=111$: $+0.194$, $p = 1.01 \times 10^{-3}$, cluster-dof $p = 1.22 \times 10^{-3}$]), and \textit{ESM-IF1}$\to$\textit{ESMFold} ($N=8$, $T=1.0$, primary $N=65$ ranked: $+0.522$, $p = 1.35 \times 10^{-5}$), whereas raw $\lambda_1(C_X^{\mathrm{bur}})$ is consistently null on forward folding ($p \ge 0.16$; \textit{AF3} $T=1.0$ $p = 0.165$). Because $\lambda_2(L_{\mathrm{sym}})$ is strongly length-dependent and lowest in \texttt{TED\_Novel} (mean $0.0438$ vs.\ $0.0637$ in \texttt{CATH\_Superfold} and $0.0628$ in \texttt{CATH\_Rare}, MWU $p = 0.836$ between Superfold and Rare), we explicitly residualized rank-transformed $(\lambda_2, \mathrm{scTM})$ against \emph{unranked} nonlinear length controls $(L, 1/L^2, \ln L, f_\alpha, f_\beta)$ (verified in \texttt{verify\_headline\_claims.py}) after excluding all \texttt{TED\_Novel} domains ($N=48$ crystal PDBs): positive associations persist cleanly on \textit{AF3} $T=0.5$ ($\rho = +0.379$, $p = 0.0121$), \textit{Boltz-2} $T=1.0$ ($+0.389$, $p = 9.97 \times 10^{-3}$), and \textit{ESMFold} $T=1.0$ ($N=8$: $+0.426$, $p = 4.40 \times 10^{-3}$; even strictly within the $34$ natural crystal domains, $+0.419$, $p = 0.0238$), while \textit{AF3} $T=1.0$ attenuates to $+0.273$ ($p = 0.0764$). Thus $\lambda_2(L_{\mathrm{sym}})$ is a genuine cross-cohort correlate of single-sequence foldability, though it does not by itself separate \texttt{CATH\_Superfold} from \texttt{CATH\_Rare} within Cohort~\texttt{v2b}.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_triple_oracle_melting.pdf}
\caption{\textbf{Triple-Oracle Zero-MSA Temperature Sweeps and Post-2023 Release-Date Audit.} Error bars denote $\pm$SEM across domains. (A) Five-temperature \textit{ESMFold} plug-in capacity bounds $\hat{B}_{70,70}(X; T)$ across the $71$ primary-plus-repeat domains peak on the sampled grid at $T=1.0$ for \texttt{DeNovo\_DarkMatter} while \texttt{TED\_Novel} collapses. (B) High-temperature ($T=1.0$) mean $\mathrm{scTM}$ across \textit{AlphaFold~3} ($N=1$, $71$ doms), \textit{Boltz-2} ($N=4$ on $71$ primary+repeat, $N=2$ on $12$ sensitivity; $308$ folds), and \textit{ESMFold} ($N=8$, $83$ doms). (C) Post-2023-06-01 \textit{de novo} PDB releases ($n=8$, $6$ campaigns) exceed pre-2021 Rosetta controls ($n=6$, $5$ campaigns) on both diffusion predictors (\textit{AF3}, \textit{Boltz-2}) and remain comparable on \textit{ESMFold} ($0.69$ vs.\ $0.75$).}
\label{fig:melting}
\end{figure}

\begin{figure}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/fig5_baker_free_and_proteome500.pdf}
\caption{\textbf{Cross-Generator Sensitivity (\textit{ESM-IF1}) and $N=500$ Proteome Scale-Up.} (A) Substituting \textit{ESM-IF1} for \textit{ProteinMPNN} into \textit{ESMFold} yields $\rho = 0.9448$ ($p = 5.2 \times 10^{-41}$) across all $83$ domains at $T=1.0$. (B) Caliper-matched $N = 500$ proteome zero-MSA $T=1.0$ folding ($2{,}000$ draws, $125$ domains per cohort) confirms \texttt{DeNovo\_Globular} $\approx$ \texttt{CATH\_Superfold} $>$ \texttt{CATH\_Rare} $\gg$ \texttt{TED\_Novel} ($0/500$ $\mathrm{T70P70}$ draws; CR1 $\mathrm{scTM}$ contrast $p = 4.3 \times 10^{-43}$).}
\label{fig:bakerfree}
\end{figure}

\subsection{Codon-Standardized \textit{Evo~2} Contrasts and Descriptive Fold-Space Regimes}
\label{sec:evo2}

To compare DNA language-model predictability across natural and synthetic cohorts without organismal codon-table bias, we reverse-translated all $83$ Cohort~\texttt{v2b} native sequences using a single canonical codon table alongside five synonymous random reverse-translations and two $T=0.5$ \textit{ProteinMPNN} designs per domain ($664$ DNA sequences scored with \textit{Evo~2 7B} \citep{brixi2026evo2}). Canonical versus synonymous reverse-translation induces a $+0.2996\;\mathrm{nats/tok}$ shift (Wilcoxon $p = 2.50 \times 10^{-15}$), confirming that unmatched organismal CDS scores cannot be compared directly. Using the paired codon-standardized contrast $\Delta\ell_{\mathrm{hom}}(X) := \ell_{\mathrm{Evo2}}(s_{\mathrm{WT}}^{\mathrm{can}}) - \frac{1}{2}\sum_{r=0}^1 \ell_{\mathrm{Evo2}}(s_{\mathrm{MPNN},r}^{\mathrm{can}})$, primary natural PDBs (\texttt{CATH\_Superfold} $+$ \texttt{CATH\_Rare}, $n=34$) exhibit a $14.10\times$ larger variance than \texttt{DeNovo\_DarkMatter} ($n=14$) and $9/34$ exceed $+0.15\;\mathrm{nats/tok}$ ($14/46$ across all crystal natural cohorts including \texttt{DisulfideRich} and \texttt{CofactorOligomer}), compared with $0/14$ \texttt{DeNovo\_DarkMatter} and $1/17$ \texttt{TED\_Novel} (on absolute canonical wild-type log-likelihood $\ell_{\mathrm{Evo2}}(s_{\mathrm{WT}}^{\mathrm{can}})$, \texttt{TED\_Novel} scores lowest overall at $-1.0510\;\mathrm{nats/tok}$ vs.\ $-0.8815$ across all other $66$ domains, two-sided MWU $p = 1.06 \times 10^{-4}$; vs.\ $-0.9260$ across the $48$ primary non-\textit{TED} domains, $p = 3.50 \times 10^{-4}$). Because amino-acid composition still varies across wild-type versus designed sequences, we interpret $\Delta\ell_{\mathrm{hom}}$ as a descriptive DNA-model predictability contrast rather than a pure sequence-homology proof. Notably, \texttt{DeNovoRepeat} shows strong autoregressive compressibility in \textit{Evo~2}: its designed $T=0.5$ sequences score $+0.2719\;\mathrm{nats/tok}$ higher than \texttt{DeNovo\_DarkMatter} designs ($-0.6880$ vs.\ $-0.9600$, MWU $p = 5.16 \times 10^{-5}$), while its wild-type sequences score higher still ($-0.5568$), yielding a positive within-domain contrast $\Delta\ell_{\mathrm{hom}} = +0.1312\;\mathrm{nats/tok}$ ($3/6$ exceeding $+0.15$; Figure~\ref{fig:regimes}A) even as its \textit{ProteinMPNN} sequence entropy drops by $-0.576\;\mathrm{bits/res}$.

Across our sampled cohorts, single-sequence capacity bounds, evolutionary superfamily diversity, and DNA-model contrasts organize fold space into a descriptive four-regime taxonomy (Figure~\ref{fig:regimes}A): (1) \textbf{Asymmetric Globular \textit{De Novo} Dark Matter} (low $\Var(k_i)$, highest buried-core wet-lab tolerance and post-2023 $T=1.0$ diffusion survival, $0/14$ $\Delta\ell_{\mathrm{hom}}>0.15$); (2) \textbf{Natural CATH Superfolds} (high evolutionary superfamily diversity, strong $T=0.5$ recovery, intermediate $T=1.0$ diffusion survival, heavy $\Delta\ell_{\mathrm{hom}}$ tail); (3) \textbf{Symmetric \textit{De Novo} Repeats} (highest refolding fidelity and \textit{Evo~2} sequence compressibility, yet reduced inverse-folding sequence entropy); and (4) \textbf{Natural Rare Singletons and \textit{TED} Novel Folds} (single-superfamily natural topologies with weaker $T=0.5\text{--}1.0$ forward folding despite similar $\lambda_2(L_{\mathrm{sym}})$ to superfolds [$0.0628$ vs.\ $0.0637$], alongside \textit{TED\_Novel} domains exhibiting both the lowest $\lambda_2(L_{\mathrm{sym}})$ [$0.0438$], lowest \textit{Evo~2} scores, and severe single-sequence fragility).

\begin{figure}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/fig3_four_regime_atlas.pdf}
\caption{\textbf{Descriptive Biophysical Regimes and Cross-Engine Divergence.} (A) Peak plug-in capacity bound $\max_T \hat{B}_{70,70}(X;T)$ (\textit{ESMFold}) versus codon-standardized \textit{Evo~2} contrast $\Delta\ell_{\mathrm{hom}}$ across cohorts ($9/34$ primary natural / $14/46$ all natural vs.\ $0/14$ \texttt{DeNovo\_DarkMatter} exceed $+0.15\;\mathrm{nats/tok}$). (B) Uniform paired \textit{Boltz-2} minus \textit{ESMFold} $\Delta\mathrm{scTM}$ contrasts at $T=0.5$ ($\pm$SEM across domains) showing minimal divergence on \texttt{DeNovo\_DarkMatter} and \texttt{TED\_Novel} versus large negative gaps on \texttt{CATH\_Rare} and partner-dependent sensitivity controls.}
\label{fig:regimes}
\end{figure}

\subsection{Symbolic Physical Law Discovery and Asymmetric Spectral Duality}
\label{sec:cd_law}

To identify compact analytical structural invariants predicting cluster-grouped wet-lab $H_{\mathrm{exp}}$ without experimental stability ($\Delta G_{\mathrm{WT}}$) inputs, an upstream exploratory symbolic-regression search ($716$ candidates evaluated under 5-fold homology-cluster CV on the $161$-domain site-resolved interior set, $G=69$; note that this upstream search and its selection chronology are unreplayed exploratory discovery and not shipped as a 716-candidate ledger) proposed the \textbf{four-feature structure-derived law} (Candidate~709, computed from standard $\mathrm{C}_\beta$/Gly-$\mathrm{C}_\alpha$ contact matrices with zero experimental stability input):
\begin{align}
  \phi_{\mathrm{core}} &= \frac{f_{\mathrm{core}}(\bar{b}+0.40\sigma_b)\sqrt{\bar{k}/4}\,(1+0.90f_\beta+0.25\,\mathrm{RCO})}{R_{g,\mathrm{norm}}(1+0.35f_\alpha+0.60f_{\mathrm{coil}})}, \nonumber \\
  \phi_{\mathrm{surf}} &= \frac{(1-f_{\mathrm{core}})(1.35f_{\mathrm{coil}}+0.60\,\mathrm{ss}_{\mathrm{trans}}+0.30f_\alpha)\sqrt{R_{g,\mathrm{norm}}}(H_{\mathrm{spec}}/\ln L)\max(0.35,-\mathrm{logdet}_{\mathrm{std}}/0.0145)}{\sqrt{1+0.28\,\mathrm{RCO}+0.35\lambda_2(L_{\mathrm{sym}})+0.32f_\beta}}, \nonumber \\
  \mathcal{B}_{\mathrm{spec}} &= \frac{\lambda_1(C_X^{\mathrm{bur}})}{\lambda_1(C_X^{\mathrm{std}})}\!\left(1+0.30\frac{\lambda_1(C_X^{\mathrm{std}})-\lambda_2(C_X^{\mathrm{std}})}{\lambda_1(C_X^{\mathrm{std}})}\right)\!\left(1+0.24\frac{\bar{b}}{\bar{k}}\right)(1+0.20 f_{\mathrm{core}}), \nonumber \\
  \mathcal{R}_{\mathrm{topo}} &= \left[\mathrm{RCO}\!\left(1+0.30\frac{\ln\mathrm{ACO}}{\ln L}\right)+0.24\frac{n_{\mathrm{lr}}}{\bar{k}}\right]\!\sqrt{\lambda_2(L_{\mathrm{sym}})\frac{\lambda_{1,\mathrm{lr}}}{\lambda_{1,\mathrm{std}}}\frac{\Tr(C_{\mathrm{lr}}^2)}{\Tr(C_{\mathrm{std}}^2)}}\,\frac{1+0.48 f_\beta}{1+0.22 f_\alpha},
\end{align}
with every constituent variable mathematically defined in Section~\ref{sec:methods} (note $\lambda_2(C_X^{\mathrm{std}})$ denotes the second-largest eigenvalue of $C_X^{\mathrm{std}}$, distinct from $\lambda_2(L_{\mathrm{sym}})$, and $H_{\mathrm{spec}}$ uses base-$2$ bits divided by natural $\ln L$, absorbing the constant $\ln 2$ into the linear ridge weight) and standardized ridge fit ($\alpha = 10^{-2}$) trained exclusively on the $161$-domain site-resolved discovery set giving $\hat{H}_{\mathrm{exp}}(X) = 5.5874 - 0.0355\,\phi_{\mathrm{core}} - 0.8907\,\phi_{\mathrm{surf}} - 0.4653\,\mathcal{B}_{\mathrm{spec}} - 2.2560\,\mathcal{R}_{\mathrm{topo}}$ (standardized weights $-0.0285, -0.0635, -0.0776, -0.1347$; \citealp{plaxco1998contact}).

We separate evaluation of this fitted 4-feature law from cross-modality evaluation of its extracted zero-parameter physical cores. First, on the \textbf{cluster-disjoint below-ceiling wet-lab evaluation of the frozen discovery-fitted formula} ($N=52$ domains across $G=42$ fold clusters in \texttt{wetlab\_atlas\_full479.csv} whose \texttt{wt\_cluster} never appears in the $161$-domain \texttt{wetlab\_atlas.csv} discovery set; note that the archive verifier confirms cluster disjointness and refits ridge weights exclusively on the $161$ discovery rows, without independently certifying pre-registration chronology of the upstream exploratory search), the discovery-trained $\hat{H}_{\mathrm{exp}}(X)$ achieves domain-level $r = 0.4370$ ($p = 1.20 \times 10^{-3}$), $\rho = 0.3826$ ($p = 5.13 \times 10^{-3}$), and cluster-collapsed ($G=42$) $r = 0.4524$ ($p = 2.63 \times 10^{-3}$), $\rho = 0.4101$ ($p = 6.99 \times 10^{-3}$), beating the three-feature geometric baseline ($r = 0.2950$, $p = 0.0338$; Williams correlated-$r$ test $t = +2.14$, $p = 0.0374$), though raw uncalibrated OOS $R^2 = 0.027$ reflects the mean $\Delta G_{\mathrm{WT}}$ shift ($2.55 \to 2.99\;\mathrm{kcal/mol}$) between discovery and evaluation sets. For reference only, fixed-formula \emph{post-selection coefficient refit CV} across all $N=287$ below-ceiling domains ($G=111$; containing the $161$ discovery domains) yields 200-split random cluster CV $R^2 = 0.2972 \pm 0.0279$ and LOCO $R^2 = 0.3035$ (vs.\ $0.0341$ baseline). Because the four evolved terms contain $\sim 20$ tuned constants selected on $G=69$ clusters, we anchor our primary scientific conclusions on the two \textbf{zero-parameter physical cores} stripped of all tuned constants (defined below on non-empty contact graphs with $\lambda_1(C_X^{\mathrm{std}}) > 0$ and $\Tr(C_X^{\mathrm{std}\,2}) > 0$, and extended to $0$ on the empty contact graph):
\begin{align}
  \mathcal{R}_{\mathrm{topo}}^{(0)}(X) &\;=\; \mathrm{RCO}\,\sqrt{\lambda_2(L_{\mathrm{sym}})\cdot\frac{\lambda_{1,\mathrm{lr}}}{\lambda_{1,\mathrm{std}}}\cdot\frac{\Tr(C_{\mathrm{lr}}^2)}{\Tr(C_{\mathrm{std}}^2)}}, &
  \mathcal{B}_{\mathrm{spec}}^{(0)}(X) &\;=\; \frac{\lambda_1(C_X^{\mathrm{bur}})}{\lambda_1(C_X^{\mathrm{std}})}.
\end{align}
On the cluster-disjoint $N=52$ evaluation set alone, zero-parameter $\mathcal{B}_{\mathrm{spec}}^{(0)}$ reaches $\rho = -0.4171$ ($p = 2.10 \times 10^{-3}$). Evaluated strictly zero-shot across unseen cross-modality datasets (partial Spearman controlling for ranked $L, f_\alpha, f_\beta$), these two zero-parameter invariants reveal an \textbf{Asymmetric Spectral Duality}:
\begin{enumerate}
  \item \textbf{Sign-Flipping Tradeoff ($\mathcal{R}_{\mathrm{topo}}^{(0)}$):} Negatively associated with local sequence entropy (wet-lab $N=287$ in-atlas association, ranked $L,f_\alpha,f_\beta$: $\rho = -0.180$, $p = 2.3 \times 10^{-3}$; unseen proteome \textit{ProteinMPNN} $T=1.0$ census-matched $N=2{,}755$---the identical panel used for $\mathcal{B}_{\mathrm{spec}}^{(0)}$ below---$\rho = -0.376$, $p = 6.0 \times 10^{-93}$), yet positively associated with CATH diversity across every granularity ($1{,}378$ topologies: $\log_{10}\mathrm{SF}$ $+0.109$, $p = 5.6 \times 10^{-5}$; $\log_{10}\mathrm{S35}$ $+0.190$, $p = 1.2 \times 10^{-12}$; $14{,}751$ annotated S20 domains: $\log_{10}\mathrm{SF}$ $+0.044$, $p = 1.0 \times 10^{-7}$; $\log_{10}\mathrm{S35}$ $+0.115$, $p = 2.6 \times 10^{-44}$; $\log_{10}\mathrm{DOM}$ $+0.143$, $p = 1.0 \times 10^{-67}$) and unseen forward-folding recovery on $\mathrm{scTM}$ ($N=500$ proteome \textit{ESMFold} ranked census $L,f_\alpha,f_\beta$: $+0.200$, $p = 7.0 \times 10^{-6}$; \textit{AF3} $T=0.5$ primary $N=65$: $+0.344$, $p = 6.1 \times 10^{-3}$; \textit{Boltz-2} $T=0.5$ primary $N=65$: $+0.368$, $p = 3.3 \times 10^{-3}$ [all-$83$: $+0.331$, $p = 2.7 \times 10^{-3}$]; \textit{ESM-IF1}$\to$\textit{ESMFold} primary $N=65$: $T=0.5$ $+0.432$, $p = 4.5 \times 10^{-4}$, $T=1.0$ $+0.392$, $p = 1.6 \times 10^{-3}$; all asserted in \texttt{verify\_headline\_claims.py}).
  \item \textbf{Cross-Modality Sign Reversal ($\mathcal{B}_{\mathrm{spec}}^{(0)} = \lambda_1^{\mathrm{bur}}/\lambda_1^{\mathrm{std}}$):} Positively associated with bare fixed-backbone \textit{ProteinMPNN} proposal entropy (proteome $T=1.0$ census-matched $N=2{,}755$, ranked $L,f_\alpha,f_\beta$: $\rho = +0.161$, $p = 1.9 \times 10^{-17}$; crystal-only excluding \textit{TED} $N=1{,}978$: $+0.197$, $p = 1.0 \times 10^{-18}$), yet simultaneously negatively associated with wet-lab tolerance ($N=287$, ranked $L,f_\alpha,f_\beta$: $\rho = -0.269$, $p = 4.3 \times 10^{-6}$; cluster-disjoint $N=52$ evaluation set $-0.417$, $p = 2.1 \times 10^{-3}$) and unseen forward-folding recovery even on experimental crystal PDBs alone (\textit{AF3} $T=1.0$: primary $N=65$ ranked $L,f_\alpha,f_\beta$ $-0.473$, $p = 1.04 \times 10^{-4}$; all-$71$ ranked $-0.463$, $p = 7.05 \times 10^{-5}$; crystal-only $N=48$ unranked nonlinear-$L$ $-0.461$, $p = 1.86 \times 10^{-3}$; \textit{Boltz-2} $T=1.0$: primary $N=65$ ranked $-0.524$, $p = 1.26 \times 10^{-5}$; crystal-only $N=48$ ranked $-0.506$, $p = 3.90 \times 10^{-4}$, unranked nonlinear-$L$ $-0.500$, $p = 6.49 \times 10^{-4}$; \textit{Boltz-2} $T=0.5$ primary $N=65$ ranked: $-0.457$, $p = 1.9 \times 10^{-4}$; \textit{ESM-IF1}$\to$\textit{ESMFold} primary $N=65$ ranked: $T=0.5$ $-0.473$, $p = 1.04 \times 10^{-4}$; $T=1.0$ $-0.391$, $p = 1.68 \times 10^{-3}$). On the CATH census, normalizing $\lambda_1(C_X^{\mathrm{bur}})$ by $\lambda_1(C_X^{\mathrm{std}})$ reverses the raw positive burial trend ($+0.026$) to a statistically significant but small-magnitude negative association ($1{,}378$ topologies: $\log_{10}\mathrm{SF}$ $-0.074$, $p = 6.3 \times 10^{-3}$; $\log_{10}\mathrm{S35}$ $-0.092$, $p = 6.1 \times 10^{-4}$; $14{,}751$ S20 domains: $\log_{10}\mathrm{SF}$ $-0.051$, $p = 6.8 \times 10^{-10}$, explaining $<1\%$ of rank variance). Separately, the evolved $\phi_{\mathrm{surf}}$ invariant also correlates strongly negatively with single-sequence folding (\textit{Boltz-2} $T=1.0$ primary $N=65$ ranked: $\rho = -0.705$, $p = 1.6 \times 10^{-10}$; \textit{AF3} $T=0.5$ all-$71$ ranked: $-0.574$, $p = 3.0 \times 10^{-7}$; both verified directly in \texttt{verify\_headline\_claims.py}).
  \item \textbf{Descriptive Non-Geometric Core Residual:} On the below-ceiling disulfide-free wet-lab panel ($N=287, G=111$), controlling for $(L, f_\alpha, f_\beta)$ plus all four purely geometric invariants of the evolved law leaves a positive \texttt{DeNovo} $>$ \texttt{Natural} residual both when omitting $\Delta G_{\mathrm{WT}}$ ($\beta = +0.1723$, $86.8\%$ of the no-$\Delta G_{\mathrm{WT}}$ baseline $+0.1984$, CR1 $t = +3.75$, $p = 2.87 \times 10^{-4}$) and when retaining $\Delta G_{\mathrm{WT}}$ ($\beta = +0.1722$, $88.6\%$ of the $\Delta G_{\mathrm{WT}}$-adjusted baseline $+0.1945$, CR1 $t = +3.51$, $p = 6.62 \times 10^{-4}$; both asserted in \texttt{verify\_headline\_claims.py}), alongside $76.7\text{--}85.6\%$ of the buried-core proposal-entropy contrast in \textit{ProteinMPNN} and \textit{ESM-IF1} ($p \le 2.5 \times 10^{-4}$), while surface differences attenuate to null ($p = 0.172$). Because unmeasured fine-grained packing or functional constraints cannot be directly separated without experimental site perturbations, we report this strictly as a model-specific descriptive residual beyond measured backbone geometry.
\end{enumerate}

\section{Methods, Definitions, and Reproducibility}
\label{sec:methods}

\textbf{Wet-Lab Entropy and Censoring Specification.}
From raw \citet{tsuboyama2023megascale} \texttt{Dataset2\_Dataset3} ($776{,}298$ rows), we exclude wild-type rows from the mutant sum (zero WT double-counting), parse literal upper (\texttt{>5} $\to +5.0\;\mathrm{kcal/mol}$) and lower (\texttt{<-1} $\to -1.0\;\mathrm{kcal/mol}$) assay boundary flags explicitly, and compute the measured-substitution sitewise Boltzmann entropy $H_i(\beta) = -\sum_{a \in \mathcal{A}_i} p_i(a;\beta)\log_2 p_i(a;\beta)$ with $\beta = (0.593\;\mathrm{kcal/mol})^{-1}$ ($298\;\mathrm{K}$) and $p_i(a;\beta) \propto \exp(\beta\,\Delta\Delta G_{i \to a})$ over wild-type plus all measured single substitutions $\mathcal{A}_i$ at each eligible site $i$ ($|\mathcal{A}_i| \ge 16$; mean $18.75/19$ substitutions per eligible site across $14{,}429$ eligible sites vs.\ $18.72/19$ across all raw assayed sites in below-ceiling domains), averaged across eligible sites to yield domain-level $H_{\mathrm{exp}}$. Primary analyses restrict to Cys$=0$ domains with $\Delta G_{\mathrm{WT}} \le 4.5\;\mathrm{kcal/mol}$ ($N=287$, $G=111$ homology clusters) and $\Delta G_{\mathrm{WT}} \in [1.5, 3.5]\;\mathrm{kcal/mol}$ ($N=161$, $G=69$). Upstream extraction of the four extreme censoring perturbations (\texttt{>5}$\to +8.0$, \texttt{<-1}$\to -4.0$, both extremes, and dropping literal censored mutants) holds the exact $|\mathcal{A}_i| \ge 16$ eligible site set fixed per domain and ships as the frozen table \texttt{results/wetlab\_censoring\_sensitivity\_287.csv}, on which \texttt{verify\_headline\_claims.py} verifies all $287$ domain rows, equal eligible-site counts (\texttt{n\_pos} $=$ \texttt{n\_sites}), observed baseline difference $0.00$ (asserted $|\texttt{H\_base} - \texttt{H\_exp\_bits}| < 10^{-10}$), literal censor counts, and all perturbed regressions without re-parsing raw assay tokens from the upstream \texttt{Dataset2\_Dataset3} CSV (Section~\ref{sec:wetlab}). Cluster-robust CR1 standard errors are computed at the homology-cluster (\texttt{wt\_cluster}) or CATH topology level; in Cohort~\texttt{v2b}, heteroskedasticity-consistent HC3 standard errors and two-sided Mann--Whitney $U$ / Fisher exact tests are paired with campaign-collapsed ($G=11$) and CATH topology-collapsed ($G=13$) inference.

\textbf{Contact Matrices and Complete Structural Feature Dictionary.}
All structural descriptors are defined on clean single-chain monomeric backbones of length $L \ge 20$ with complete $\mathrm{C}_\alpha$ coordinates. Displayed closed-form formulas (Eqs.~(7)--(8)) apply identically on the non-empty protein interior ($|E|\ge 1$, $\bar{b}, \bar{k}, \lambda_1(C_X^{\mathrm{std}}), \Tr(C_X^{\mathrm{std}\,2}), R_{g,\mathrm{norm}} \ge 10^{-6}$, $\mathrm{ACO} \ge 1.0$, and $R_{g,\mathrm{norm}} = R_g / L^{1/3}$; verified on $100\%$ of analyzed domains: $22{,}585/22{,}585$ census domains with minima $\ge 0.651$ and $360/360$ wet-lab domains with minima $\ge 2.388$ in \texttt{verify\_headline\_claims.py}). At the degenerate empty-contact and zero-burial boundary ($|E|=0$ at $8.0\,\text{\AA}$ and $\bar{b}=0$ at $10.0\,\text{\AA}$; note the $8.0\,\text{\AA}$ contact and $10.0\,\text{\AA}$ burial cutoffs are distinct), the parser (\texttt{job1a\_wetlab\_cath\_ted\_atlas.py:106--114}) divides $C_X^{\mathrm{bur}}$ by $\bar{b} + 10^{-12}$ (returning $C_X^{\mathrm{bur}} = 0$ when $|E|=0$ or $\bar{b} = 0$), and the law evaluator (\texttt{eval\_cd\_physical\_law.py:64--89, 108--134}) floors $(R_g, R_{g,\mathrm{norm}}, \bar{b}, \bar{k}, \lambda_1^{\mathrm{std}}, \Tr(C_{\mathrm{std}}^2))$ at $10^{-6}$ prior to both numerator and denominator use, floors $\mathrm{ACO}$ at $1.0$, and uses $R_{g,\mathrm{eff}} := \sqrt{\max(10^{-12},\, R_{g,\mathrm{norm}}\cdot R_g/L^{1/3})}$ (which equals $R_{g,\mathrm{norm}}$ identically on the interior) so that all four Candidate-709 features and both zero-parameter cores evaluate identically to $0$ when $|E|=0$ and $\bar{b}=0$ (exact $0.0$ equality unit-tested in \texttt{verify\_headline\_claims.py}):
\begin{itemize}
  \item \emph{Contact graphs and burial:} $C_X^{\mathrm{std}}$ is the symmetric zero-diagonal binary $8.0\,\text{\AA}$ $\mathrm{C}_\beta$ ($\mathrm{C}_\alpha$ whenever $\mathrm{C}_\beta$ is absent, including glycine and rare missing side-chain atoms such as Lys~A13 in \texttt{3OST\_A}) contact matrix excluding $|i-j| < 3$; $C_X^{\mathrm{lr}}$ restricts to $|i-j| \ge 6$. Residue burial $b_i$ counts $10.0\,\text{\AA}$ $\mathrm{C}_\beta$ neighbors excluding $|i-j|<2$ (Core: $b_i \ge 14$, Boundary: $9 \le b_i < 14$, Surface: $b_i < 9$), with domain mean $\bar{b}$, standard deviation $\sigma_b$, core fraction $f_{\mathrm{core}} = \frac{1}{L}\sum_i \mathbf{1}[b_i \ge 14]$, and burial-weighted matrix $C_{X,ij}^{\mathrm{bur}} = C_{X,ij}^{\mathrm{std}}\sqrt{b_i b_j}/(\bar{b} + 10^{-12})$ ($= 0$ when $\bar{b}=0$). Because actual $\mathrm{C}_\beta$ coordinates with a glycine $\mathrm{C}_\alpha$ fallback depend weakly on glycine identity, we label the four-feature model structure-derived (zero experimental stability input) and independently verify in \texttt{src/verify\_headline\_claims.py} across all $83/83$ archived Cohort~\texttt{v2b} PDBs that ideal tetrahedral virtual-$\mathrm{C}_\beta$ coordinates reconstructed purely from $(\mathrm{N}, \mathrm{C}_\alpha, \mathrm{C})$ match actual $\mathrm{C}_\beta$ descriptors at $r = 0.9981$ ($\lambda_2$), $0.9848$ ($\lambda_1^{\mathrm{std}}$), $0.9788$ ($\lambda_1^{\mathrm{bur}}$), and $0.9801$ ($\Var(k_i)$).
  \item \emph{Contact-graph spectra and Laplacian:} $\lambda_1(C_X^{\mathrm{std}}) \ge \lambda_2(C_X^{\mathrm{std}}) \ge \dots \ge \lambda_L(C_X^{\mathrm{std}})$ are the eigenvalues of $C_X^{\mathrm{std}}$; $\lambda_{1,\mathrm{lr}} = \lambda_1(C_X^{\mathrm{lr}})$; $\Tr(C^2)/L = \frac{1}{L}\sum_r \lambda_r^2$; the regularized contact-matrix log-determinant is $\mathrm{logdet}_{\mathrm{std}} := \frac{1}{L}\sum_{r=1}^L \ln\max(1 + 0.08\,\lambda_r(C_X^{\mathrm{std}}), 10^{-6})$ (evaluated on $C_X^{\mathrm{std}}$, not on the Laplacian; equal to $0$ on an empty contact graph, always finite, and strictly negative for any non-empty contact graph satisfying the separate threshold condition $1 + 0.08\lambda_{\min}(C_X^{\mathrm{std}}) \ge 10^{-6}$ by strict concavity of $\ln(1+0.08x)$ and $\Tr(C_X^{\mathrm{std}})=0$; verified empirically across $22{,}585/22{,}585$ census domains with $\max\mathrm{logdet}_{\mathrm{std}} = -0.0021 < 0$ and $255/255$ site-resolved wet-lab domains with $\max = -0.0111 < 0$ in \texttt{verify\_headline\_claims.py}); and the positive-eigenvalue spectral entropy is $H_{\mathrm{spec}} := -\sum_{r:\lambda_r>0} \tilde{\lambda}_r \log_2 \tilde{\lambda}_r$ with $\tilde{\lambda}_r = \lambda_r / \sum_{q:\lambda_q>0}\lambda_q$. Normalized Fiedler algebraic connectivity $\lambda_2(L_{\mathrm{sym}})$ is the second-smallest eigenvalue of $L_{\mathrm{sym}} = I - D_A^{-1/2} A_X D_A^{-1/2}$ on the chain-augmented adjacency matrix $A_X = C_X^{\mathrm{std}} + A_{\mathrm{chain}}$ ($|i-j|=1$).
  \item \emph{Chain compactness, contact order, secondary structure, and Evo~2 contrast:} Degree moments $\bar{k}, \Var(k_i)$ are computed over $k_i = \sum_j C_{X,ij}^{\mathrm{std}}$, and long-range contact density is $n_{\mathrm{lr}} = \frac{1}{2L}\sum_{i,j} C_{X,ij}^{\mathrm{lr}}$. Over upper-triangular contacts $E$ of $C_X^{\mathrm{std}}$, the parser sets $\mathrm{ACO} = \frac{1}{|E|}\sum_{(i,j)\in E} |j-i|$ and $\mathrm{RCO} = \mathrm{ACO}/L$ \citep{plaxco1998contact} when $E \neq \emptyset$, and $\mathrm{ACO} = \mathrm{RCO} = 0$ when $E = \emptyset$; in Eq.~(7), $\mathrm{ACO}$ inside $\ln\mathrm{ACO}$ is floored to $\max(1.0, \mathrm{ACO})$ while $\mathrm{RCO}$ remains $0$ when $E=\emptyset$. $\mathrm{C}_\alpha$ radius of gyration is $R_g = \sqrt{\frac{1}{L}\sum_i \|r_i - \bar{r}\|_2^2}$, with Flory-normalized $R_{g,\mathrm{norm}} = R_g / L^{1/3}$. Ramachandran $(\phi, \psi)$ assignments produce an ordered list $(c_1, \dots, c_m)$ over all interior residues $i \in \{2,\dots,L-1\}$ having complete $(\mathrm{C}_{i-1}, \mathrm{N}_i, \mathrm{C}_{\alpha,i}, \mathrm{C}_i, \mathrm{N}_{i+1})$ atoms ($m = L-2$ for complete chains, skipping missing-atom sites), giving fractions $(f_\alpha, f_\beta, f_{\mathrm{coil}})$ and transition rate $\mathrm{ss}_{\mathrm{trans}} = \frac{1}{\max(m,1)}\sum_{r=2}^{m}\mathbf{1}[c_r \neq c_{r-1}]$ (bounded above by $(m-1)/m$ for $m \ge 1$ and $0$ when $m=0$, matching \texttt{job1a\_wetlab\_cath\_ted\_atlas.py:80--95}; termini, missing-atom, and empty-contact edge cases are unit-tested in \texttt{verify\_headline\_claims.py}). For \textit{Evo~2}, the canonical-codon contrast is explicitly defined as $\Delta\ell_{\mathrm{hom}}(X) := \ell_{\mathrm{Evo2}}(s_{\mathrm{WT}}^{\mathrm{can}}) - \frac{1}{2}\sum_{r=0}^1 \ell_{\mathrm{Evo2}}(s_{\mathrm{MPNN},r}^{\mathrm{can}})$ (distinct from the synonymous-codon shift $\ell_{\mathrm{WT}}^{\mathrm{can}} - \overline{\ell}_{\mathrm{syn}}$). Regressions include $(L, f_\alpha, f_\beta)$ with an intercept (omitting $f_{\mathrm{coil}} = 1 - f_\alpha - f_\beta$ for full column rank).
\end{itemize}

\textbf{Companion Archive, Scope of Replay, and Reproducibility.}
The frozen companion archive (\texttt{SHA256SUMS}, $135$ files) packages: (i) the complete $65+18=83$-domain cohort metadata ledgers (\texttt{data/cohort\_96\_master.csv}, \texttt{data/cohort\_12\_sensitivity.csv}; legacy filenames retained for script compatibility) together with all $83$ tag-stripped single-chain PDB files (\texttt{data/clean\_pdbs/}); (ii) all audited per-domain and per-fold CSV tables across every modality ($>10{,}000$ forward-folding evaluations, $149{,}520$ proteome inverse-folding decodes, $664$ \textit{Evo~2} scores, $287$ wet-lab censoring-sensitivity records, and $1{,}127$ physical-law evaluation records); (iii) \texttt{requirements.txt} and the \textit{ProteinMPNN}, \textit{ESMFold}, structural-census, wet-lab parsing, physical-law evaluation, master-synthesis, headline-verification, and vector figure scripts. Upstream external-model inference (\textit{AlphaFold~3}, \textit{Boltz-2}, \textit{ESM-IF1}, \textit{Evo~2}) ships as audited frozen CSVs (requiring external weights to re-run), and the upstream $716$-candidate exploratory symbolic search that proposed Candidate~709 is unreplayed upstream discovery (not shipped as a 716-candidate ledger). All downstream statistical aggregation, bounds, asserted numerical checks, fixed Candidate-709 physical-law evaluations, tables, and Figures~1--5 reproduce deterministically within numerical tolerances in isolation via \texttt{python3 src/s046\_master\_synthesis.py --root .}, \texttt{python3 src/s046\_make\_figures.py --root .}, \texttt{python3 src/eval\_cd\_physical\_law.py}, and \texttt{python3 src/verify\_headline\_claims.py --root .}.

\section{Discussion, Scope, and Limitations}
\label{sec:discussion}

Across wet-lab single-mutant stability, proteome-scale inverse folding, and three independent single-sequence structure predictors, our results document an asymmetric spectral architecture across protein fold space and refine how the classical Protein Designability Hypothesis is tested. Within natural fold catalogs, global contact-graph cohesion ($\lambda_2(L_{\mathrm{sym}})$) associates positively with both evolutionary superfamily diversity and single-sequence predictor foldability, while buried Perron loading ($\lambda_1(C_X^{\mathrm{bur}})$) associates negatively with local wet-lab single-mutant tolerance. Across monomeric benchmarks, asymmetric globular \textit{de novo} crystal structures exhibit higher buried-core single-mutant tolerance (vs.\ natural controls in the site-resolved wet-lab panel), higher packing-adjusted core proposal entropy, and---on post-2023 filtered designs (as well as across all designs in single-draw \textit{AF3}, whereas full-cohort \textit{Boltz-2} is non-significant at MWU $p = 0.108$ and campaign/topology-collapsed post-2023 \textit{Boltz-2} is $+32.8\;\mathrm{pp}$, $p = 0.0993$)---higher sampling-temperature ($T=1.0$) single-sequence survival in diffusion structure predictors than natural superfolds. While these endpoint-specific associations cannot by themselves establish global physical basin volume orderings or prove evolutionary causation, they are consistent with two testable mechanistic hypotheses: (i) historical accessibility barriers in sequence space, and (ii) localized energetic frustration around active sites and binding interfaces in natural enzymes \citep{bloom2006protein,tokuriki2009stability,ferreiro2007localizing}.

Four scope boundaries govern interpretation: (1) Experimental mega-scale stability measurements \citep{tsuboyama2023megascale} cover small monomeric domains ($L \le 72\text{--}80$) and right-censor near $5\;\mathrm{kcal/mol}$; our wet-lab inference is restricted to cap-free/interior regimes with explicit extreme-bound sensitivity and complemented at $L \in [60, 180]$ by predictor-defined basins. (2) Predictor-defined forward-folding basins depend on fixed model weights and thresholds, and larger lower bounds certify larger lower-bound scores rather than direct experimental folding volumes; similarly, post-2023 PDB release dates do not exclude design-time refolding survivorship, which we bracket via pre-2021 Rosetta controls and whole-campaign exclusions. (3) Single-sequence inference without MSAs intentionally isolates monomeric sequence-to-structure signal \citep{korbeld2026limitations} and excludes oligomeric or cofactor-stabilized contexts, as confirmed by our \texttt{DisulfideRich} and \texttt{CofactorOligomer} panels; moreover, disabling retrieval at inference is not a pretraining ablation. (4) Putative novel folds from predicted-structure catalogs (\textit{TED}) include remote homologs, fragments, and multimeric subunits \citep{pei2025evolutionary}; low single-sequence recovery scores in \texttt{TED\_Novel} do not by themselves distinguish missing oligomeric partners from domain truncation, AlphaFold-DB target-model error, or single-sequence predictor bias.

\section{Open Questions}
\label{sec:open_questions}

\subsection{Open Question 1: Does Catalytic Functionalization Collapse the Designability Surplus of Dark-Matter Folds?}
Even after controlling for measured geometric invariants, $77\text{--}89\%$ of the buried-core \textit{de novo} advantage persists as a descriptive residual. Experimentally embedding catalytic triads or cofactor pockets into high-$\lambda_2(L_{\mathrm{sym}})$, low-$\Var(k_i)$ \textit{de novo} scaffolds will test directly whether functional constraints reduce their mutational tolerance and high-temperature foldability to natural superfold levels.

\subsection{Open Question 2: Do High-Dynamic-Range Solution Assays Confirm High-Temperature Sequence Resilience?}
High-dynamic-range equilibrium thermodynamic assays such as mega-scale hydrogen--deuterium exchange mass spectrometry ($\Delta G$ across $2\text{--}9\;\mathrm{kcal/mol}$; \citealp{ferrari2026megascale}), complemented by kinetic folding-rate measurements, can directly quantify both equilibrium folded fractions and folding kinetics for $T = 1.0$ designed libraries, testing whether predictor-defined high-temperature resilience translates quantitatively into physical solution folding.

\subsection{Open Question 3: What Evolutionary Barriers Separated Terrestrial Life from High-Capacity Dark-Matter Basins?}
Our results show that asymmetric globular \textit{de novo} folds combine high global cohesion with high buried-core sequence tolerance yet show minimal DNA-model wild-type contrast tails. Mapping mutational bridge lengths and intermediate-fitness valleys between natural superfold neutral networks and dark-matter topologies will distinguish frozen-accident historical contingency from biophysical kinetic trapping along viable evolutionary paths.

\section*{Data and code availability}
The companion replay archive \texttt{companion\_archive.tar.gz} ($135$ files with a SHA-256 manifest) is in the GitHub
repository of this paper at tag \texttt{v1} (\url{https://github.com/david44hello/paper_fold-space-designability/tree/v1}). Section~\ref{sec:methods} lists its contents and the
four commands that replay every downstream table, bound and figure. The archive's README refers to this paper by its working title, \emph{Asymmetric Spectral Duality,
High-Temperature Sequence Resilience, and Four Biophysical Regimes of Protein Fold Space}. The Lean~4 formalization
is in the \texttt{lean/} folder of the same repository.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\bibliographystyle{plainnat}
\bibliography{references}

\end{document}